\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads

\kiwititle{Karlin's endpoint conjecture}{Karlin's endpoint conjecture for the Landau--Kolmogorov inequality}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
Among functions on a compact interval with prescribed uniform bounds on the function and its $n$th derivative, the sharp bound for the $k$th derivative is attained at either endpoint, for every $1\le k<n$. We prove this by comparing interpolation kernels near the boundary and using stationarity at a possible interior maximum elsewhere. Explicit tests on the half-line give the endpoint lower bounds. Three terminal derivative orders admit separate dual arguments. The finite comparisons use integer arithmetic for $18{,}879$ pairs of orders and a separate check for the second derivative.
\end{abstract}
\maketitle

\section{The endpoint problem}

Suppose that both a function and its $n$th derivative are bounded on an interval. Where can an intermediate derivative be largest? For a given function the answer may be anywhere. Karlin's conjecture concerns the upper envelope over the whole class.

For $n\ge2$, $1\le k<n$, $0\le\sigma<\infty$ put
\[
 m_k(x,\sigma)=\sup\{|f^{(k)}(x)|:\ f\in W^{n,\infty}[-1,1],\
                  \|f\|_\infty\le1,\ \|f^{(n)}\|_\infty\le\sigma\}.
\]
The last norm is essential; use the $C^{n-1,1}$ representatives. We take real functions. A phased real part gives the same pointwise suprema for complex functions.

Write $\sigma_n=2^{n-1}n!$ and $r=n-k$.

\begin{theorem} In the full range above,
\[
 \max_{x\in[-1,1]}m_k(x,\sigma)=m_k(1,\sigma)=m_k(-1,\sigma).
 \tag{1}
\]
For $-1<x<1$ we have $m_k(x,\sigma)<m_k(1,\sigma)$ in each of the following ranges:
\begin{itemize}
\item $k=n-1$ and $\sigma>0$,
\item $n\ge4$, $k=n-2$ and $\sigma>0$,
\item $n\ge5$, $k=n-3$ and $\sigma\ge\sigma_n$,
\item $n\ge7$, $3\le k\le n-4$ and $\sigma\ge\sigma_n$.
\end{itemize}
\end{theorem}

Karlin~\cite{Karlin} and Pinkus~\cite{Pinkus} studied the extremizing polynomials and splines. We use Shadrin's formulation of Karlin's conjecture~\cite[Conjecture 1.1]{Shadrin}. By the known endpoint description, (1) identifies the sharp constant with the magnitude of the endpoint derivative of the corresponding Zolotarev polynomial or spline~\cite[Corollary 1.2]{Shadrin}.

As surveyed by Shadrin~\cite[p.~1]{Shadrin}, earlier work covered all caps for $n=2$ (Landau, Chui and Smith), $n=3$ (Sato, Zvyagintsev and Lepin) and $n=4$ (Zvyagintsev, Naidenov), and the Chebyshev cap $\sigma_n$ (Eriksson). Shadrin's Theorem 1.5 covers $k\le n-2$ for $n=5,6$, $k\le n-3$ for $7\le n\le9$ and $k\le6$ for $n=10,11$. We use Theorem 1.3 for $\sigma\le\sigma_n$ and Theorem 1.4 for $k=1$. The latter also treats $k=2$, using a graph for a finite set of orders. Section 7.1 supplies a replacement. All Shadrin numbers refer to the preprint~\cite{Shadrin}. The abstract of the journal article~\cite{Published} announces the polynomial case $\sigma\le\sigma_n$.

Two earlier announcements also bear on the scope of the conjecture. Shadrin reported a solution for all caps and almost all $k$ when $n\le20$ in a 2010 conference abstract~\cite{Sozopol}. His seminar abstract of 5 January 2016~\cite{Talk} announces an outline of a proof on a finite interval. It specifies no parameter range. We have not located a published account of that proof.

The proof of (1) and the four strict comparisons were in the repository on 14 December 2026~\cite{First}. Liu's preprint~\cite{Liu}, dated 17 December and registered on 18 December, proves (1) by another method. Its Theorem A gives strict comparison at every interior point for all $1\le k<n$ when $\sigma\ge\sigma_n$, including the two lowest orders. It also treats near equality and transition lengths. Appendices B and C here include strict comparisons below that cap for $\sigma>0$ in the first two ranges above.

\subsection{How the orders enter}

Near an endpoint we need an estimate sharp enough to compare with the true endpoint value, which can be much smaller than the Chebyshev bound at the rescaled length. We use the same interpolation system at both points and compare the two error kernels. Away from the endpoint, stationarity at a putative maximum lets us eliminate the largest term in a different interpolation formula. We then need only lower bounds at the endpoint, which we obtain by testing functions built from decaying exponentials.

Appendix A gives the interpolation and barrier arguments. For $r=1,2,3$ the stationary comparison has too few nodes. Appendices B, C and D handle these three orders separately by displacing an endpoint functional and estimating the cost. Thus it remains to consider the following range.

We prove strict comparison at every interior point for
\[
 n\ge7,\qquad k\ge3,\qquad r\ge4,\qquad \sigma\ge\sigma_n .
 \tag{2}
\]
Together with the low orders and the appendices this suffices for (1). Sections 2--4 give the interior bounds and Section 5 the endpoint tests. Section 6 compares them analytically outside a finite set of pairs $(n,k)$. Section 7 treats those pairs by integer arithmetic, uniformly over the cap.

\subsection{Normalization}

Change variables to $[0,L]$, $L=2(\sigma/\sigma_n)^{1/n}\ge2$, by $F(t)=f(-1+2t/L)$. On this interval impose
\[
 \|F\|_\infty\le1,\qquad \|F^{(n)}\|_\infty\le\sigma_n .
\]
Put
\[
 D_s=T_n^{(s)}(1),\qquad
 E_k=\sup |F^{(k)}(0)|,\qquad
 M_k=E_k/D_k,\qquad T_n(\cos v)=\cos(nv),
\]
and
\[
 \alpha=k/n,\qquad H=k(1-\alpha^2),\qquad j=\min(k,r).
\]
The quantities $E_k$ and $M_k$ depend on $L$. All our comparisons for $L\ge2$ are uniform in $L$. We have $0<M_k\le1$ by restriction to $[0,2]$ and the known Chebyshev case. If strict comparison fails, by compactness as in Appendix A.1, and reflection, some $F$ attains the global maximum of the derivative magnitude at $0<d\le L/2$. In particular
\[
 |F^{(k)}(d)|/D_k\ge M_k,\qquad F^{(k+1)}(d)=0 .
 \tag{3}
\]

\section{Enlarging the endpoint neighborhood}

Here is the precise variant of Appendix A.2--A.4 we need. For $0<b\le0.48$ put
\[
 \xi_i=1-\cos(i\pi/n),\qquad P_b(X)=\prod_{i=0}^{n-2}(\min(b,\xi_i)-X).
\]
Suppose $0<d_0<b$ and
\[
 n(2b)^{n-1}<1,\qquad
 2 b^k \prod_{i=0}^{k-1}\frac{n+i}{2i+1}
       <1-(1-d_0/b)^r.
 \tag{4}
\]
If the smallest root of $P_b^{(k)}$ exceeds $d_0/2$, then (3) is impossible for $d\le d_0$.

Indeed, the lemmas in Appendix A.2--A.3 apply. The first-knot estimate $|1-K(t)|\le n(2t)^{n-1}$ uses just the first test in (4), and the number of indices with $\xi_i<b$ is at most $n/3+1\le n-1$. The polynomials in (A11) have degree at most $n-1$ and nonnegative roots. Their ordered roots are bounded below termwise by the corresponding roots of $P_b$, by (A6). This remains true after differentiation. To see it for equal degrees, a simple critical point between distinct consecutive roots increases weakly with any root, by implicit differentiation of the logarithmic derivative equation. Use continuity for multiple roots, then iterate. For smaller degrees append roots tending to $+\infty$ and normalize the extra factors to tend to one; the finite derivative roots converge, by polynomial convergence on compact sets. Terms whose $k$th derivative vanishes need no comparison.

Thus each nonzero $k$th derivative of a term (A11), divided by its value at zero, has the form $\prod_i(1-x/z_i)$ with $z_i>d_0/2$. Its absolute value is at most one on $[0,d_0]$. Since all those initial derivatives have a common sign within each expansion, we have the \emph{absolute} comparisons of (A9); the signs at zero are unchanged, and signs away from zero are not needed. This factor two in the permitted distance is useful. Formula (A13) and the error estimate up to (A14) now give the claim at $d=d_0$ by (4). For $0<d<d_0$, multiply $b$ by $d/d_0$; the new capped roots are at least the old ones times this factor, so monotonicity and scaling prove the claim throughout.

For a uniform sufficient condition use
\[
 b=\frac{0.70\alpha}{1+\alpha/2},\qquad
 d_0=\begin{cases}
 0.25\alpha^2,& k\ge25,\\
 0.31\alpha^2,& k\ge50\quad\text{(optional stronger choice)}.
 \end{cases}
 \tag{5}
\]
It suffices to check $n(2b)^{n-1}<1$, automatic for $n\ge100$ since $b\le7/15$. In fact, (A7) is the barrier of $P_b$ at $-u$. With $u=0.08\alpha^2$, the bound from Appendix A.4 is
\[
 \alpha\Psi(u,b)/n\le\frac1{0.08k}+2.5+\frac1{0.70}.
\]
The derivative-root lower bound $k/\Psi-u$ of Appendix A.3 exceeds $d_0/2$ in both choices. Also the left side of the second test in (4) is at most $2(0.35e)^k<0.59$ by Appendix A.4, whereas the right side is at least $1-\exp[-(0.25/0.70)kr/(k+r)]>0.70$ for $k\ge25,r\ge4$. Clearly $d_0<b$.

\section{Stationarity before the first node}

Put $c=\max(0,d-1)$ so $[c,c+2]\subset[0,L]$. Use $f(x)=F(1+c-x)$ on $[-1,1]$; the point in question becomes $x=(1-d)_+$. Use the notation
\[
 B_s=\frac{n^2-s^2}{2s+1}=\frac{D_{s+1}}{D_s},
 \quad B=B_k,\quad t=B(1-x),\quad
 \beta=\frac{B_{k+1}}B,\quad \gamma=\frac{B_{k+2}}B ,
\]
\[
 Y(t)=f^{(k)}(x)/D_k,\quad
 V(t)=T_n^{(k)}(x)/D_k,\quad
 Q(t)=T_n^{(k+1)}(x)/D_{k+1}.
\]
Thus $V'=-Q$ and at our point $Y'=0$. Let $0<t_1<\cdots<t_m$ be the roots of $Q$, $m=r-1$. Call $0<t<t_1$ the near region, and $t_1\le t\le B$ the central region. We will have available in these regions respectively the bounds on $|Y|$
\[
 W=\frac{n-1}{(k+1)(n-1+k)}
       \left(4+\frac{2(k+1)}{r-1}\right)^\alpha,\qquad
 C=\frac3{2k+1}.
 \tag{6}
\]
These are Shadrin~\cite[Proposition 2.5 and Corollary 7.2]{Shadrin} at cap $\sigma_n$, see also (6.4) there. Here $k\ge3$, $k\le n-4$, and we impose the required stationarity for $W$.

For sharper estimates, put
\[
 Q_i(t)=Q(t)/(1-t/t_i),\qquad
 d_i=\frac{2-t_i/B}{(2k+1)t_i}>0 .
\]
The interpolation in Appendix A.5, before absolute values, gives
\[
 Y(t)=aQ(t)-t\sum_i d_i a_i Q_i(t)-\frac tr Q(t)w(t),
 \qquad |a|,|a_i|,|w|\le1.
 \tag{7}
\]
Indeed $a=Y(0)$ and $a_i=Y(t_i)/V(t_i)$ have modulus at most one by the nodal comparison proved in Appendix A.5; $V(t_i)=t_i(2-t_i/B)Q'(t_i)/(2k+1)$ by the differentiated Chebyshev equation. Finally $w(t)$ is the ratio of the divided differences of order $r$ of $Y,V$ at $0,t_1,\ldots,t_m,t$. By the simplex formula this is the average of $Y^{(r)}/V^{(r)}$, a function bounded by one in magnitude, evaluated at the randomly weighted sum of these nodes with weights uniform on the simplex. This holds at the indicated Sobolev regularity by the integral formula or smooth approximation. At a node we can just use nodal interpolation.

For $0<t<t_1$ we have
\[
 |w'(t)|\le 2/(t_m-t).
\]
Indeed condition on all simplex weights except those of $t,t_m$. The random argument is then uniform on an interval $[z+ht,z+ht_m]$ with $h>0$, $z,h$ fixed under the conditioning. Both $(t_m-t)(1\pm w(t))$ are nonincreasing, by integrating nonnegative functions over shrinking intervals. Now use differentiability of $w$ from (7).

At stationarity use $Y-(Q/Q')Y'$ in (7), eliminating $a$. Since $t_m\ge B$,
\[
 |Y|\le\frac{\sum_i d_i Q_i^2}{|Q'|}
       +\frac{Q^2}{r|Q'|}\frac{1+t/B}{1-t/B}.
 \tag{8}
\]
In detail the residual multiplier of $d_i a_i$ is $Q_i^2/Q'$, and that of $1/r$ is $(Q^2/Q')(w+tw')$. Suppose §2 excludes $d\le d_0$ and put $t_0=Bd_0$. If $t_0\ge t_1$ the near region is empty for (3); otherwise the following are bounds for the first term, \emph{either} of which may be used:
\[
 \frac2{2k+1}e^{-(\beta-1/t_1)t_0},\qquad
 \frac2{2k+1}(1+\beta t_0)e^{-\gamma t_0}.
 \tag{9}
\]
In fact $\sum Q_i/t_i=-Q'$ and the largest $Q_i$ is $Q_1\le e^{-(\beta-1/t_1)t}$, since $\sum1/t_i=\beta$. Alternatively
\[
 \sum Q_i^2/t_i=-QQ'+t((Q')^2-QQ'')
 \le |Q'|(Q+t|Q'|).
\]
Here $Q''\ge0$ and $Q+t|Q'|$ is nonincreasing up to $t_1$. The root products give $Q\le e^{-\beta t}$ and $|Q'|\le\beta e^{-\gamma t}$ there, with $\gamma\le\beta$.

For the second term of (8) take
\[
 \min\left\{\frac{1+d_0}{1-d_0}\frac{e^{-\beta t_0}}{r\beta},
     \ \frac{B(1+d_0)(1-d_0)^{r-1}}{r(r-1)}\right\}.
 \tag{10}
\]
Indeed $\psi=-Q'/Q=\sum1/(t_i-t)$ is increasing and is at least $m/(B-t)$ by convexity, since the roots have mean $B$. The logarithmic derivative of the second term is at most $-\psi+1/(B+t)+1/(B-t)\le0$. Evaluate at $t_0$, using either $\psi\ge\beta$, $Q\le e^{-\beta t_0}$ or $\psi\ge m/(B-t_0)$, $Q\le(1-d_0)^m$ by arithmetic-geometric means.

\section{The central region}

We first give a bound for $k\ge25$. Set
\[
 D=n^2-(k+1)^2,\quad
 d_c=1-\sqrt{1-k(k+1)/n^2},\quad t_c=Bd_c,\quad
 \delta=\sum_i d_i=1-\beta-1/r.
\]
The last equality follows from $\sum1/t_i=\beta$ by substitution; $\delta\le2\beta/(2k+1)\le1/k$. We have $t_1\ge t_c\ge H/4$ by (A18). For $s=k+1$, $x=\cos v$, the function $z(v)=(\sin v)^s Q(B(1-\cos v))$ solves
\[
 z''+h(v)z=0,\qquad h(v)=n^2-s(s-1)/\sin^2 v ,
\]
and stays positive while $h\le0$ in the first quadrant. Define
\[
 \begin{aligned}
 P(t)&=Q^2+\frac{t(2-t/B)}{(2k+3)\beta}(Q')^2 ,\\
 F_0&=\frac{(2k+3)\beta}{2k+1}
       +\frac12\sqrt{\frac{(2k+3)\beta}{t_c(2-d_c)}},\\
 E(u)&=\sqrt{\frac{2-u/B}{(u/B)D}}
          \left(1-\frac{\beta u-1}{r-2}\right)^{r-2}
          \qquad(t_c\le u\le t_1).
 \end{aligned}
\]
We claim
\[
 |Y|\le \left[1+\min(B,4H)\left(\frac1r+\sqrt{\delta F_0}\right)\right] E(t_c)
 \qquad(t_1\le t\le B).
 \tag{11}
\]

In the $x$ coordinate, $P=Q^2+(1-x^2)Q_x^2/D$ is nondecreasing in $x\in[0,1]$ by (A18); it is thus nonincreasing in $t$. At $t_1$, $|Q'(t_1)|=Q_1(t_1)/t_1$, and
\[
 Q_1(t_1)\le\left(1-\frac{\beta t_1-1}{r-2}\right)^{r-2}
\]
by arithmetic-geometric means. Thus $\sqrt{P(t_1)}\le E(t_1)$. Logarithmic differentiation of the root product gives
\[
\begin{gathered}
\sum_i d_i Q_i^2 =\frac{-2x QQ'+t(2-t/B)((Q')^2-QQ'')-mQ^2/B}{2k+1} \\
=\frac{(2k+3)\beta}{2k+1}P+x QQ'-\frac{mQ^2}{B(2k+1)} .
\end{gathered}
\]
For the second equality use $t(2-t/B)Q''+(2k+3)xQ'+(2k+3)\beta Q=0$. The identities extend to the roots. Therefore $\sum_i d_i Q_i^2\le F_0 P$, since $t(2-t/B)\ge t_c(2-d_c)$. By Cauchy–Schwarz in (7),
\[
 |Y(t)|\le(1+Gt)\sqrt{P(t)},\qquad G=1/r+\sqrt{\delta F_0}.
 \tag{12}
\]
Both $E(u)$ and $uE(u)$ are decreasing on their defining range. Indeed the logarithmic derivative of the latter is at most $1/(2u)-\beta(r-2)/(r-1-\beta u)<0$: $\beta\ge(1-1/r)(2k+1)/(2k+3)>0.72$ and $H=k r(n+k)/n^2>6$ for $k\ge25,r\ge4$ (use monotonicity in both $k,r$). These estimates prove (11) when $B\le4H$.

For completeness we treat long intervals in $t$ without a loss growing like $B$. If $B>4H$ then $\alpha^2<1/8$. Put
\[
 t_a=B\left(1-\sqrt{1-2k(k+1)/n^2}\right)\le H,\qquad
 a=\max(t_a,t_1).
\]
The inequality follows by rationalizing the difference, using $2k(k+1)/n^2<0.26$. For $t\in[t_a,B]$, $n^2/2\le h\le n^2$, $D>0.85n^2$, and $s^2\cot^2 v/h\le(k+1)/k$. The energy $J=z^2+(z')^2/h$ is nonincreasing in $v$ since $h'\ge0$. Also
\[
 (\sin v)^{2s}P=z^2+(z'-s\cot v\,z)^2/D
\]
lies between $J/4$ and $4J$, by the preceding bounds and $(p+q)^2\le2(p^2+q^2)$. Consequently if $4a\le t\le B$, then
\[
 \sqrt{P(t)}\le4(2a/t)^{s/2}\sqrt{P(a)}
\]
by $\sin^2 v=(t/B)(2-t/B)$. Thus $(1+Gt)\sqrt{P(t)}\le (1+4Ga)E(t_1)$, using $(1+Gt)/(1+4Ga)\le t/(4a)$ and $s\ge26$. The same bound for $t_1\le t\le\min(B,4a)$ follows by monotonicity of $P$. If $a=t_a$ use $t_a\le H$; if $a=t_1$ use monotonicity of $uE(u)$ and $t_c\le t_a$. This proves (11).

Two useful simplifications are
\[
 \sqrt{\delta F_0}\le 1.5/\sqrt H,\qquad
 E(t_c)\le \sqrt{\frac{2-d_c}{d_cD}}e^{1-\beta t_c}.
 \tag{13}
\]
Indeed $t_c(2-d_c)=H(k+1)/(2k+1)$, so $F_0\le2.1\sqrt{k/H}$. For $r\ge50$, $D\ge0.98(n^2-k^2)$ and $d_c\ge k(k+1)/(2n^2)$, so in (13) the square root bounding the prefactor of $E(t_c)$ is at most $2.1/\sqrt{kH}$.

\subsection{An analytic small-order bound}

For $3\le k\le5$ and $n-k\ge6$ we have $|Y|<1/5$ throughout the central region. Every $x$ there lies between adjacent roots $\xi'\le x\le\xi$ of $T_n^{(k+1)}$. Their gap is at most one: this is immediate for equal signs or if one root is zero. For a pair straddling zero, symmetry and the equation at zero give $\sum_\xi 1/\xi^2=n^2-(k+1)^2$ over all $r-1$ roots, so the nearest positive root has square at most $1/(n+k+1)$. Now apply nodal comparison to $f(x+\lambda(y-\xi))$ with $\lambda=(1+x)/(1+\xi)$, and likewise to $\xi'$ with $\lambda=(1-x)/(1-\xi')$. Both rescalings are admissible on $[-1,1]$, and the smaller reciprocal dilation is at most $1+(\xi-\xi')/2\le3/2$ by weighted averaging.

By Naidenov, Nikolov and Shadrin~\cite[Theorem 1.3]{NNS}, the magnitude of the largest interior critical value of $T_n^{(k)}$, divided by $D_k=T_n^{(k)}(1)$, is at most
\[
 \frac{1}{2k+1}\left(\frac{5}{k+5}\right)^2\frac{2+\sqrt{10}}5 .
\]
After nodal comparison and dilation, multiply this bound by $(3/2)^k$. Replacing $(2+\sqrt{10})/5$ by $1033/1000$ gives respective bounds below $0.195,0.180,0.179$, each strictly below $1/5$. The finite proof uses $1/5$ for $12\le n\le80$ and $3\le k\le5$.

\section{Endpoint tests on the half-line}

The spectral factor of $1+v^{2n}$ supplies a family of exponentially decaying functions. Set $\theta=\pi/(2n)$, $\omega_i=e^{i(2i-1-n)\theta}$,
\[
 p(z)=\prod_{i=1}^n(z+\omega_i)=\sum_{i=0}^n b_i z^i,\qquad
 b_i=b_{n-i},\quad b_0=1,\qquad
 \frac{b_{i+1}}{b_i}=\frac{\cos(i\theta)}{\sin((i+1)\theta)}.
\]
Indeed inversion permutes the $\omega_i$, whose product is one. With $q=e^{2i\theta}$, shifting the factors gives $(\omega_n+z)p(qz)=(\omega_n-z)p(z)$, which yields the coefficient ratio. Pairing the roots also gives $p(z)p(-z)=1+(-1)^nz^{2n}$, hence $|p(iv)|^2=1+v^{2n}$. Let $G_*$ be the exponential sum on the half-line with Laplace transform $1/p$ and $H_*=G_*^{(n)}$. Expanding $1/p(z)=p(-z)/(1+(-1)^nz^{2n})$ at infinity gives the initial derivatives of $G_*$ as successive coefficients of $z^{-1},z^{-2},\ldots$ by integration by parts. Each exponential solves the same equation of order $2n$. Consequently
\[
 H_*^{(i)}(0)=(-1)^{i+1}b_{i+1}\ (0\le i<n),\qquad
 H_*^{(n)}=(-1)^{n+1}G_*.
\]
For $0\le i\le n-1$, $z>0$, define
\[
 U_i(z)=(-1)^{i+1}\int_0^\infty e^{-zy}H_*^{(i)}(y)\,dy,\qquad
 R=\frac{b_{k-1}}{b_k},\quad S=\frac{b_k}{b_{k+1}},\qquad
 \mathcal R=\frac{b_k\sigma_n^\alpha}{D_k}.
\]

\emph{Coefficient identity.} We have
\[
 \frac{U_i(z)}{b_i}=
 \sum_{\ell=0}^{n-1}\frac{b_\ell z^\ell}{p(z)}
     \frac{\cos(i\theta)\cos(\ell\theta)}
          {\cos((i-\ell)\theta)} .
 \tag{14}
\]
Indeed $U_0=1-z^n/p(z)$ and $U_i=b_i-z U_{i-1}$ by integration by parts. In the numerator after multiplication by $p$, let $N_{i\ell}$ be the proposed coefficient including the factor $b_i$. Then $N_{i0}=b_i$ and $N_{i\ell}+N_{i-1,\ell-1}=b_i b_\ell$ for $1\le i\le n-1$, $1\le\ell\le n$, setting $N_{in}=0$. This follows immediately from the coefficient ratios and the cosine subtraction formula, proving (14).

The trigonometric factor is $1/(1+\tan(i\theta)\tan(\ell\theta))$; set its value at $\ell=n$ to zero. Thus $U_i/b_i$ is nonincreasing in $i$ and in $z$. For the latter statement differentiate the expectation with weights $b_\ell z^\ell/p(z)$ in $\log z$; the covariance with $\ell$ is nonpositive by opposite monotonicities. Applying the recurrence on either side of $k$ yields
\[
 \frac1{1+zS}\le \frac{U_k(z)}{b_k}\le\frac1{1+zR}.
 \tag{15}
\]

Use half-line tests $g(t)=\int_0^\infty w(y)H_*(t+y)\,dy$ with integrable real weights specified below. If $\|g\|_\infty\le F$ and $\|g^{(n)}\|_\infty\le G$ for $F,G>0$, dilate the argument by $(\sigma_n F/G)^{1/n}$, divide the values by $F$ and restrict to $[0,L]$. This gives
\[
 M_k\ \ge\ \mathcal R\,\frac{|g^{(k)}(0)|/b_k}{F^{1-\alpha}G^\alpha}.
 \tag{16}
\]
With $W(v)=\int_0^\infty e^{ivy}w(y)\,dy$, $g$ and $g^{(n)}$ are, up to sign, the inverse Fourier transforms on $t\ge0$ of
\[
 \frac{(iv)^n W(v)}{p(iv)},\qquad \frac{W(v)}{p(iv)}
\]
respectively, with factor $1/(2\pi)$. Indeed the zero extension of $H_*$ has transform $(iv)^n/p(iv)-1$, and the subtracted constant contributes zero since the weights, extended by zero, are continuous and vanish at nonpositive arguments. Both transforms after filtering are integrable.

\emph{First test.} For $w(y)=zye^{-zy}$ the transform has modulus $z/(z^2+v^2)$, so we may take $F=G=1/2$. The jet magnitude is $-z U_k'(z)$. Apply the mean value theorem in $\log z$ between $1/(2R)$ and $2/R$, using (15). This gives
\[
 M_k\ge\mathcal R\,1.44\left(\frac1{1+S/(2R)}-\frac13\right),
 \tag{17}
\]
since $2/\log4>1.44$ (a negative bound is trivial). We will use
\[
 S/R\le(1+1/k)(1+1/r)
\]
by the sine ratios and concavity of sine on the first quadrant.

\emph{Fractional test.} For $0<z\le1.5$ use $w(y)=2\sqrt{y/\pi}\,e^{-zy}$. Set
\[
 \begin{aligned}
 \Delta&=\frac{z(S-R)}{1+zS},\\
 F&=\frac1\pi\left(\frac{2.78}{\sqrt{2n/\pi-1.5z}}+\frac{2.3}{n}\right),\\
 G&=\min\left\{\frac1{\sqrt z},\frac{n}{\pi(n-1)z^{3/2}}\right\}.
 \end{aligned}
\]
For $n\ge11$ we claim
\[
 M_k\ge \mathcal R\,
 \frac{\sqrt R(1-4\sqrt\Delta/\pi)}
 {(1+zR)^{3/2}F^{1-\alpha}G^\alpha}.
 \tag{18}
\]
The point of this test is the gain $F=O(n^{-1/2})$.

First,
\[
 \frac{|g^{(k)}(0)|}{b_k}=
 \frac1\pi\int_0^\infty
     \frac{U_k(z)-U_k(z+x)}{b_k x^{3/2}}\,dx.
\]
Indeed use $\int_0^\infty(1-e^{-xy})x^{-3/2}dx=2\sqrt{\pi y}$, absolute integrability against the decaying modes, and monotonicity. By (15) the integrand before $x^{-3/2}$ is at least the positive part of
$1/(1+zS)-1/(1+(z+x)R)$. Substituting $u=xR/(1+zR)$ gives the lower bound
\[
 \frac{\sqrt R}{(1+zR)^{3/2}}\frac2\pi
 \left(\arccos\sqrt\Delta-\sqrt{\Delta(1-\Delta)}\right).
\]
Here the lower limit for the positive part is $u=\Delta/(1-\Delta)$. The last factor including $2/\pi$ is at least $1-4\sqrt\Delta/\pi$ by differentiation in $\sqrt\Delta$.

Next, $W(v)=(z-iv)^{-3/2}$. Absolute integration for the last derivative gives the bound $G$: for its first entry use $\int_0^\infty(1+v^2)^{-3/4}dv\le1+2<\pi$, and for its second use $\int_0^\infty(1+v^{2n})^{-1/2}dv\le1+1/(n-1)$.

\subsection{The uniform bound for the function itself}

For the $g$ integral use $y=1/v$ on the positive half-axis. By reciprocity of $p$, writing $p(iy)=|p(iy)|e^{i\phi(y)}$, $\phi(0)=0$, we obtain
\[
\begin{gathered}
g(T)=\frac1\pi\operatorname{Re}\left[e^{3\pi i/4} \int_0^\infty \frac{e^{i(\varphi(y)+T/y)}}{\sqrt y}\, \frac{dy}{\sqrt{1+y^{2n}}(1+z^2y^2)^{3/4}}\right], \\
 \varphi(y)=\phi(y)-\tfrac32\arctan(zy).
\end{gathered}
\]
On $0\le y\le a=\sqrt{1-2/n}$ the function $\varphi$ is convex with
$\varphi'\ge p_0=2n/\pi-1.5z>0$. Indeed $\phi'(y)=\operatorname{Re}\sum_j(\omega_j+iy)^{-1}$. Expanding at zero gives even coefficients $(-1)^i\sum_j\omega_j^{-2i-1}=\csc((2i+1)\theta)$ for $0\le i<n$, by a geometric sum. Since the denominator is $1+y^{2n}$ with numerator degree at most $2n-2$, this yields, at $v=y^2$,
\[
 \phi'(y)=\frac{\sum_{i=0}^{n-1} c_i v^i}{1+v^n},
 \qquad c_i=\csc((2i+1)\theta)=c_{n-1-i}.
\]
The weighted mean of $i$ in the numerator is at least $(n-1)v^{n-1}/(1+v^{n-1})$: in each reflected pair the share on the larger index is at least $v^{n-1}/(1+v^{n-1})$ and at most $1/2$. This lower bound on the mean is at least $nv^n/(1+v^n)$ since $n-1-nv-v^n\ge0$. Thus $\phi'$ is nondecreasing there and $\phi'(0)=\csc\theta\ge2n/\pi$. The integral beyond $a$ costs at most
\[
 2(1-(1-2/n)^{1/4})+\frac1{n-1/2}\le 2.3/n
\]
by splitting at one (use the mean value theorem and $n\ge11$).

For the remaining decreasing weight bounded by one, layer cake reduces matters to
\[
 \left|\int_0^b y^{-1/2} e^{i\Theta(y)}\,dy\right|\le 2.78/\sqrt{p_0},
 \qquad \Theta(y)=\varphi(y)+T/y,\quad 0<b\le a,\quad T\ge0.
 \tag{19}
\]
Write $s=\Theta(y)-\min_{[0,b]}\Theta$ with the natural extended value at zero. On each of at most two monotone branches, the change of variables gives density
$1/(\sqrt y\,|\Theta'(y)|)$ as a function of $s>0$, extended by zero past the branch. Each is nonincreasing: $\sqrt y\,\Theta'(y)=\sqrt y\,\varphi'(y)-T y^{-3/2}$ increases. The tangent line to $\varphi$ at $y$ gives
\[
 s\le\big(\sqrt{y\varphi'(y)}-\sqrt{T/y}\big)^2
\]
by minimizing the tangent line plus $T/u$ over all $u>0$. Hence the density is at most
\[
 \frac1{\sqrt{s}\,(\sqrt{p_0}+\sqrt T/y)}.
\]
If two points $y_-<y_+$ correspond to the same $s$, the secant slope of $\varphi$ is $T/(y_-y_+)\ge p_0$. Thus the sum of the two upper bounds is at most $1/\sqrt{p_0s}$, by $1/(1+p)+1/(1+q)\le1$ for $pq\ge1$. The same bound trivially holds for a single branch, including $T=0$.

The total density is decreasing, so integrate its superlevel intervals. At height $h$ the length is at most $1/(p_0 h^2)$, and the magnitude of the integral of $e^{is}$ over the interval is bounded by $2\sin(\tfrac12\min(\pi,1/(p_0 h^2)))$. The densities are integrable so the interchange is legitimate. After scaling $h$ by $\sqrt{p_0}$, the constant in (19) is bounded by
\[
 \frac2{\sqrt\pi}+2\int_{1/\sqrt\pi}^\infty\sin\left(\frac1{2u^2}\right)du
 \le \frac2{\sqrt\pi}+\sqrt\pi-\frac{\pi^{5/2}}{120}
       +\frac{\pi^{9/2}}{17280}<2.78 ,
\]
by the fifth-degree upper Taylor polynomial. This proves the bound $F$ and completes (18).

\section{Explicit bounds without computation over orders}

We record a uniform estimate on the common factor in (17) and (18):
\[
 \mathcal R\ge
 \sqrt{\frac{1-\alpha^2}{\pi j}}\,
 (\pi n/2)^{\alpha/2}
 \exp\left(-\frac1{12j}-\frac1{12k}-\frac1{12(n+k)}-0.0724H\right).
 \tag{20}
\]
Here are the details of the constants. Let $J(u)=\int_0^u\log\cot(\pi t/2)\,dt$. In $b_j=\sec(j\theta)\prod_{i=1}^j\cot(i\theta)$ split each logarithm into $-\log(i\theta)$ and $\log(i\theta\cot(i\theta))$. For the latter decreasing function the right sum differs from $n$ times the integral on $[0,j/n]$ by at least the final value minus the initial value. Since $\sec(j\theta)j\theta\cot(j\theta)\ge1$, Stirling's inequalities give
\[
 b_k=b_j\ge\frac{e^{nJ(\alpha)-1/(12j)}}{\sqrt{2\pi j}},
\]
using $J(1-u)=J(u)$. Apply the same factorial bounds, $\sqrt{2\pi s}(s/e)^s$ below and this times $e^{1/(12s)}$ above, to
\[
 D_k=\frac{n}{n+k}\frac{(n+k)!\,2^k k!}{r!(2k)!},
 \qquad \sigma_n=2^{n-1}n!.
\]
The exponential cost in $\mathcal R$ apart from the three indicated Stirling errors is
\[
 n\int_0^\alpha\left(1-\log4+\log\frac{1-t^2}{t\cot(\pi t/2)}\right)dt
 \le \tfrac12(\log\pi-1)H<0.0724H
\]
by the series calculation in Appendix A.6. The square-root factors give (20).

All decimal constants in the following bounds can be read as rationals. For example the numerical inequalities can be checked with $3.14159<\pi<3.14160$ and exponential series (for $0\le x\le10$, truncate at $60$ and bound the remainder by twice the next term).

\subsection{\texorpdfstring{Both $k,r\ge50$}{Both orders at least 50}}

Then $H\ge0.75j$ by considering $\alpha\le1/2$ and $\alpha\ge1/2$. In (20), if $\alpha\le1/2$ the leading factor is at least $\sqrt{0.75/(\pi j)}$. If $\alpha\ge1/2$, the two factors before the exponential together are at least
$\sqrt{1.5/\pi}\, n^{-r/(2n)}\ge\sqrt{1.5/\pi}\,(2r)^{-1/4}$,
using $n\ge2r$ and monotonicity of $(\log n)/n$. The three errors sum to at most $1/(4j)$. By (17), $S/R\le1.02^2$ and hence
\[
 M_k\ge 0.20\, j^{-1/2} e^{-0.073H}.
\]

Use $d_0=0.31\alpha^2$ from (5). We have $\beta\ge(1-1/r)(2k+1)/(2k+3)\ge0.96$ and $t_0=0.31kH/(2k+1)\ge0.153H$. In (9) the first exponential is at most $e^{0.62-0.146H}$ since $t_1\ge H/4$. Using the first entry of (10) bounds the total near contribution by $4j^{-1}e^{-0.146H}$. This is below $M_k$ since $(20/\sqrt{50})e^{-0.073\cdot37.5}<1$.

By (11)–(13), $H/r=\alpha(1+\alpha)\le2$, and $t_c\ge H/4$, the central contribution is at most
\[
 (9+6\sqrt H)\frac{2.1}{\sqrt{kH}}e^{1-0.24H}.
\]
Its ratio to the endpoint lower bound is at most $10.5(9/\sqrt H+6)e^{1-0.167H}<1$ since $H\ge37.5$.

\subsection{\texorpdfstring{$n\ge256$ and $3\le k\le49$}{Large n, small k}}

Use (18) with $z=1/10$. For transparency, the following bounds keep the factor $n^{\alpha/2}$ from (20) until it cancels. We have $\alpha\le49/256$, $H\ge0.963k$,
\[
 F\sqrt n\le1.156,\qquad G\le\sqrt{10},\qquad
 0.984\,\frac{k\pi}{2n}\le R\le\frac{k\pi}{2n\cdot0.954}.
\]
Indeed $\cos(k\theta)\ge0.954$ and $\sin(k\theta)/(k\theta)\ge0.984$ by quadratic lower bounds. Also
\[
 S-R=\frac{\sin(2\theta)}{2\cos(k\theta)\cos((k-1)\theta)}
 \le \frac{\pi}{512\cdot0.954^2},\qquad
 1-\frac4\pi\sqrt\Delta>0.966 .
\]
Substituting these estimates gives
\[
\begin{gathered}
M_k\ge \frac{\sqrt{0.963\cdot0.984/2}\cdot0.966}{1.156}\, e^{-1/18-1/3072}\, \\
(1.156\sqrt{\pi/20})^{k/256} \exp\left(-0.0724 k-\frac{0.15\pi k}{512\cdot0.954}\right) >0.543 e^{-0.077k}.
\end{gathered}
\]
Here $j=k$, and $(1+zR)^{-3/2}\ge e^{-1.5zR}$. For the last comparison the prefactor including $e^{-1/18-1/3072}$ exceeds $0.543$, and $1.156\sqrt{\pi/20}>e^{-0.79}$.

For $k\le29$, (6) suffices: $W\le1.34/(k+1)<C$ using $r\ge207$, and $C<0.543e^{-0.077k}$ by checking $k=3,29$ and concavity of $\log(2k+1)-0.077k$.
For $k\ge30$ use $d_0=0.25\alpha^2$ from (5). Then $\beta\ge0.96$, $t_0\ge0.118k$, $t_0/t_1\le0.50$. The first entries of (9) and (10) sum to at most $3e^{-0.112k}/k$, strictly below the endpoint lower bound. For the central region use the same central estimate as in §6.1 (it needs $r\ge50$ and $\beta\ge0.96$). Its ratio to the new lower bound is at most
\[
 \frac{2.1}{0.543\sqrt{0.963}}\frac{9+6\sqrt{k}}{k}
 e^{1-(0.24\cdot0.963-0.077)k}<1
\]
by evaluating at $30$ and monotonicity.

\subsection{\texorpdfstring{$n\ge256$ and $4\le r\le49$}{Large n, small r}}

Here $j=r$, $k\ge207$, $\alpha>0.8$, $r\le B\le1.13r$, $r\le H\le2r$. In (20), the product of the factors before the exponential equals
\[
 \sqrt{(1+\alpha)/\pi}\,(\pi/2)^{\alpha/2}n^{-r/(2n)}
 \ge \sqrt{1.8/\pi}\,(\pi/2)^{0.4} e^{-r(\log256)/512}.
\]
The Stirling errors sum to less than $0.022$ and $S/R\le(1+1/207)(1+1/4)$. Thus (17) gives
\[
 M_k>0.35 e^{-0.156r}.
\]

Take $d_0=0.31\alpha^2>0.20$ by (5), so $t_0\ge0.20r$ and $\beta>0.746$. If the near region occurs, $t_0<t_1$; the first entry of (9) is at most $e^{1-0.149r}/207$. For $r\ge5$ the second entry of (10) is at most
\[
 \frac{1.13\cdot1.2}{r-1}\,0.8^{r-1},
\]
using decrease in $d_0$. The sum is below $0.35e^{-0.156r}$: after division by that lower bound the first term is below $0.054$ at $r=49$ and the second below $0.87$ at $r=5$, the respective worst ends. For $r=4$, $d_0\ge0.30$ and $B\le1.01r$; use $1.01\cdot1.30\cdot0.70^3/3$ instead for (10), again sufficient.

In the central region, for $r\le24$, $C\le3/415<0.35e^{-0.156\cdot24}$. For $r\ge25$, $d_c\ge0.40$, $D\ge0.96(n+k)r$, $\beta>0.95$. Thus (13) gives $E(t_c)\le0.107 e^{1-0.38r}/\sqrt r$, while the bracket in (11) is at most $2.13+1.695\sqrt r$. The product is at most $0.24 e^{1-0.38r}<0.35 e^{-0.156r}$.

This completes the analytic comparisons. The only orders not covered in (2) are $7\le n<256$, $\min(k,r)<50$.

\section{The remaining finite inequalities}

Here we use the integer calculation. The loops and integer tests are described explicitly below. In particular this is not numerical optimization over the function class or a check at sampled values of $\sigma$.

For every $7\le n<256$, $3\le k\le n-4$, $\min(k,n-k)<50$, the replay computes an upper bound for (3) and verifies a strictly larger lower bound on $M_k$.

\emph{Upper bounds.} Start with (6) in the near and central regions. In each region take the better of the available bounds, then take the larger of the two regional bounds.

\begin{itemize}
\item For $n\ge16$, $n\le80$, $r\le7$, take $b$ from (5) capped at $0.39,0.42,0.46$ according as $n<20$, $20\le n<50$, $n\ge50$, except that $(n,r)=(16,4)$ uses $b=0.39$. Set $d_0=0.999b$ for $r=4$ and $0.8b$ otherwise. Check (4) and the derivative-root test of §2. To check the latter, put $y_i=\min(b,2\sin^2(i\theta))-d_0/2$ for $0\le i\le n-2$. The elementary symmetric polynomials of degrees $0,\ldots,r-1$ of these signed numbers are the coefficients at degrees $n-1,\ldots,k$ of $P_b(d_0/2-X)$. The code computes these symmetric polynomials for \emph{lower} rounded values of $y_i$ by multiplying $\prod(1+y_i X)$ up through degree $r-1$. Their strict positivity makes the $k$th derivative in $X$ positive for $X\ge0$ for the polynomial with those rounded roots, hence gives the required root comparison for the true roots by monotonicity from §2.
\item Otherwise, for $n\ge16$ and $k\ge25$ take the first choice in (5), checking $n(2b)^{n-1}<1$. In both collar cases the additional near estimate is the \emph{second} entry of (9) plus (10).
\item For $k\ge25$ use (11) as an additional central estimate. For $3\le k\le5$ and $12\le n\le80$ use the analytic bound $1/5$ from §4.
\end{itemize}

\emph{Lower bounds.} For $7\le n\le15$ first try the same triples as in Appendix D.5. For the triple $u<v<w$ in units of $10^{-6}$, form
\[
 A(y)=2^{n-1}\big(2(u-y)_+^n-2(v-y)_+^n+(w-y)_+^n\big),\qquad y\ge0.
\]
To verify that the oscillation is less than two, divide each of $[0,u]$, $[u,v]$ and $[v,w]$ into $32$ equal parts. On a part $[p,q]$, the Bernstein coefficients of $(z-y)_+^n$ are zero if $z\le p$, and $(z-p)^{n-i}(z-q)^i$ for $0\le i\le n$ if $z\ge q$, by the binomial theorem. The combined coefficients bound the range by convexity; include also zero beyond $w$. Thus a constant shift gives an admissible function since the last derivative has magnitude at most $\sigma_n$. The endpoint lower bound is
\[
 \frac{\sigma_n(2u^r-2v^r+w^r)}{r!D_k}.
\]
All $n\le11$ pass this spline test. For any pair not passing it, or with $n>15$, try (17), then (18) with $z=0.10,0.25,0.50,1,1.50,0.03$ in that order, stopping at the first strict success.

\emph{Arithmetic.} All interval endpoints are integers in units $10^{-34}$. The basic operations round outward by integer division; square roots use integer square root. Machin's formula with alternating arctangent series encloses $\pi$. The sine series through degree $31$ with error between zero and the degree-$33$ term encloses $\sin(i\theta)$ for $0\le i\le n$. The integer bisection for the $n$th root encloses $\sigma_n^{1/n}$; the $b_i$ are formed from their trigonometric ratios, and $D_k$ by exact division.

In (6) the exponent $\alpha$ of a base greater than one is rounded \emph{up} to a multiple of $2^{-20}$; the value is enclosed by twenty square-root steps consuming the numerator bits from least significant to most significant. The decays $e^{-t}$ used for upper bounds are majorized by $(1+t/2^{24})^{-2^{24}}$. When choosing between bounds the code chooses by upper endpoints. In (18) it avoids fractional powers in the comparison: if $Y_*$ is the computed upper bound and $J_*$ is the numerator including $\mathcal R$, check positivity and compare $(J_*/Y_*)^n$ with $F^rG^k$, using a lower endpoint on the left, upper endpoints on the right. These last integer powers have equal scaling because $r+k=n$.

The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/r411-karlin-endpoint/checks/karlin-finite.py}{archived Python program}~\cite{Archive}, run with assertions enabled, gives the following counts.

\begin{center}\small\begin{tabular}{lr}\hline
Test & Number\\\hline
Pairs & 18,879\\
First strict success: spline & 40\\
First strict success: (17) & 13,683\\
First strict success: (18) & 5,156\\
Additional collar checks by polynomial & 260\\
Additional collar checks by barrier & 13,430\\
\hline\end{tabular}\end{center}

In particular every residual pair has a strict contradiction to (3). Together with §6 this proves strict comparison throughout (2).

\subsection{The second derivative}

Shadrin's argument for $k=2$ in~\cite[Theorem 1.4]{Shadrin} uses a lower estimate for $4\le n\le15$ from a Maple plot in Lemma 10.2. We give an alternative for $\sigma\ge\sigma_n$. Appendices B, C and D cover $n=3,4,5$, respectively. For $n\ge6$ apply~\cite[Proposition 2.5, (6.4) and Corollary 7.2]{Shadrin} as in (6). Use the stationary bound $W$ with $k=2$ in the near region and the bound $3/5$ in the central region for $n=6,7$. For $n\ge8$ the two dilations in §4.1 and the nodal comparison of Appendix A.5 give
\[
 |Y|\le (3/2)^2\,\frac15\left(\frac57\right)^2\,1.033 < \frac6{25}.
\]
For $n\ge256$ use §6.2 with $j=k=2$, replacing $1/18$ by $1/12$ in the Stirling error. This gives
\[
 M_2>0.528e^{-0.154}>1.34/3\ge W.
\]
For $6\le n<256$ compare the larger of $W$ and the central bound with the same lower tests and outward rounding as above. Include the $n=6$ triple from Appendix D.5. The program
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/r411-karlin-endpoint/checks/karlin-low-orders.py}{\texttt{karlin-low-orders.py}}
uses the routines in \texttt{checks/karlin-finite.py}. Run it from their parent directory with assertions enabled. Ten cases pass the spline test and the other 240 pass (18). This completes the second derivative comparison and hence (1), using the results cited in §1 and Appendices B--D.

\Needspace{10\baselineskip}
\section*{Appendix A. The interpolation system}
\setcounter{section}{0}
\renewcommand{\theHsection}{A.\arabic{section}}
\renewcommand{\thesection}{A.\arabic{section}}

\section{Normalization}

In this appendix we generally assume
\[
 n\ge7,\qquad k\ge3,\qquad n-k\ge4,\qquad L\ge2. \tag{A1}
\]
The nodal comparison in §A.5 also applies at $k=2$, $n\ge6$. We impose
\[
 \|F\|_\infty\le1,\qquad \|F^{(n)}\|_\infty\le\sigma_n\quad\text{on }[0,L].
 \tag{A2}
\]
Restriction to $[0,2]$ and the Chebyshev case of Shadrin's theorem give
\[
 E_s=\sup |F^{(s)}(0)|\le D_s=T_n^{(s)}(1),\qquad 1\le s<n .
 \tag{A3}
\]
The class is compact in $C^{n-1}$. Values at $n$ distinct points and the Taylor remainder bound control the initial coefficients by Vandermonde inversion. Applying Arzelà--Ascoli to the derivatives gives the claim, since the last Lipschitz bound is closed under uniform limits.

\section{A common alternating interpolation system}

Here we obtain the contact and knot information needed later. We include the construction to specify the precise interlacing, orientation and first-knot control; it does not require an explicit solution for the knots of a perfect spline.

Take $F$ attaining $F^{(n-1)}(0)=E_{n-1}$. There is a signed measure $\mu$ on $[0,L]$ such that
\[
 \begin{aligned}
 G^{(n-1)}(0)&=\int G\,d\mu-\int_0^L K(t)G^{(n)}(t)\,dt,\\
 K(t)&=\int\frac{(y-t)_+^{n-1}}{(n-1)!}\,d\mu(y),\\
 E_{n-1}&=\|\mu\|_{\rm TV}+\sigma_n\int_0^L|K(t)|\,dt .
 \end{aligned}
 \tag{A4}
\]
Indeed extend the endpoint functional by Hahn–Banach on the embedding $G\mapsto(G,G^{(n)}/\sigma_n)$ into $C[0,L]\oplus_\infty L^\infty[0,L]$. The first component is given by $\mu$; testing polynomials gives the moments
$\int y^j\,d\mu=(n-1)!\mathbf1_{\{j=n-1\}}$ for $0\le j<n$. Taylor integration identifies the second component on \emph{all} of $L^\infty$, since every bounded function occurs there for some $G$ in the linear space. These arguments also show that any measure with these moments gives the identity and hence an upper bound by the sum of norms.

Thus $K=1$ on $t\le0$ and $K=0$ on $t\ge l=\max\operatorname{supp}\mu$. The positive and negative parts of $\mu$ are supported where $F$ is $1$ and $-1$, respectively, and $F^{(n)}=-\sigma_n\operatorname{sgn}K$ a.e. where $K\ne0$ on the interval. The two sign supports are compact and separated, so the support of $\mu$ has finitely many consecutive sign blocks (maximal successive runs of a common sign). Write $N$ for the number of sign changes, so there are $N+1$ blocks.

There is no open interval of zeros of $K$ before $l$. Otherwise, since $K^{(n)}=(-1)^n\mu$ distributionally, there is no measure on that interval. The part of $\mu$ to its right has all moments through degree $n-1$ zero, by the polynomial formula for $K$ on the interval. Deleting that part keeps the required moments, leaves $K$ unchanged to the left and zeroes it to the right, strictly decreasing the norm sum in (A4), a contradiction.

In fact $K$ has only finitely many zeros before $l$. Within any interval on which $\mu$ has one sign, $n+1$ distinct zeros would imply that $\mu$ vanishes strictly between the first and last: the divided difference on the zeros of order $n$ integrates against $\mu$ a kernel of one strict sign in the open span and zero outside it. This is the elementary positivity of the divided difference of $(y-t)_+^{n-1}$ in $t$ up to sign. For instance the usual kernel $[x_0,\ldots,x_n] (x-y)_+^{n-1}$ for ordered nodes is positive inside by the recursion expressing it as
\[
 \frac{y-x_0}{x_n-x_0}[x_0,\ldots,x_{n-1}] (x-y)_+^{n-2}
 +\frac{x_n-y}{x_n-x_0}[x_1,\ldots,x_n] (x-y)_+^{n-2}.
\]
Start with the triangular kernel at $n=2$ and use continuity; the reversed power gives the same assertion up to sign since their signed difference is a polynomial of degree $n-1$. The absence of measure would make $K$ a polynomial on the span and hence identically zero there. Partitioning at the finitely many sign gaps proves finiteness.

Let $\tau_1<\cdots<\tau_m$ be the sign-changing zeros of $K$ before $l$. We claim that there are $n+m$ points $y_0<\cdots<y_{n+m-1}$ in $[0,l]$ such that, with $Z=(-1)^{n-1}F$,
\[
 \begin{gathered}
 Z(y_i)=(-1)^i,\qquad
 Z^{(n)}(t)=(-1)^{n+j}\sigma_n
 \quad\text{a.e. on }(\tau_j,\tau_{j+1}),\\
 \tau_0=0,\quad\tau_{m+1}=l,\qquad
 y_{j-1}<\tau_j<y_{n+j-1}\quad (1\le j\le m).
 \end{gathered}
 \tag{A5}
\]

Here are the sign counts. In passing from $p$ alternating nonzero values to a derivative one gets $p-1$ alternating signs starting with the opposite sign, by successive differences. Including a zero value before or after the list adds one more difference on that side. For absolutely continuous functions the signs can be sampled on sets of positive measure. For differentiating $K$ all the way to its measure derivative we may first convolve with a nonnegative smooth compact mollifier of sufficiently small radius: strict signs and strict differences at finitely many samples persist and the sign blocks of the measure cannot increase, since their supports are separated.

\begin{itemize}
\item Starting with the $m+1$ alternating signs of $K$ and a final zero past $l$ gives $m+1$ alternating signs of $K'$ starting negative. Each further differentiation gives one extra sign by compact support of the derivatives, retaining the starting sign. Therefore $(-1)^n\mu$ has at least $n+m$ alternating signs starting negative. If $\mu$ starts with sign $(-1)^n$, there must be at least $n+m+1$ blocks.
\item The $N+1$ alternating contacts of $F$ force $N+1-n$ alternating signs of $F^{(n)}$ on $(0,l)$, starting with $(-1)^n$ times the first contact sign if the count is positive. Only $m+1$ signs are available, starting negative. Hence $N\le n+m$, and if the initial sign of $\mu$ were $(-1)^n$ the required $m+1$ signs would start positive, impossible. Thus it starts with $(-1)^{n-1}$.
\item Choose $y_i$ to be the \emph{last} point of each of the first $n+m$ sign blocks. If $y_{j-1}\ge\tau_j$, the remaining contacts starting there require $m-j+1$ alternating signs of $Z^{(n)}$ starting with $(-1)^{n+j-1}$, opposite to the first available sign. This proves the left inequality in (A5).
\item Strictly after $\tau_j$, the measure must have at least $m-j+2$ sign blocks meeting that open ray. Indeed start just after the zero where $|K|$ is small, take $m-j+1$ alternating values with the first larger in absolute value, and end with zero beyond $l$. The first derivative has at least $m-j+2$ alternating signs there, and subsequent derivatives retain this many using the final compact-support zero only. Mollification can be restricted to radius less than the distance of the starting sample from $\tau_j$. If $y_{n+j-1}\le\tau_j$, at most $N-(n+j-1)\le m-j+1$ blocks would remain. This proves (A5).
\end{itemize}

Finally $K$ has no zero on $[0,b]$ whenever $n(2b)^{n-1}<1$. Indeed the moment formula for the untruncated power gives
\[
 |1-K(t)|\le \frac{\|\mu\|_{\rm TV}t^{n-1}}{(n-1)!}
 \le n(2t)^{n-1}\qquad (t\ge0)
\]
by (A3), since $D_{n-1}=\sigma_n$. Also the contact spacing obeys
\[
 y_i\ge \xi_i:=1-\cos(i\pi/n)\qquad (0\le i\le n,\ i<n+m).
 \tag{A6}
\]
Otherwise take $y_i/\xi_i<\gamma<1$. The function $Z(\gamma t)-T_n(1-t)$ has weakly alternating signs at the $n+2$ ordered points
$y_0/\gamma,\ldots,y_i/\gamma,\xi_i,\ldots,\xi_n$.
This contradicts its strictly one-signed $n$th derivative: the first and last $n+1$ points give opposite weak signs of the $n$th divided difference. The strict derivative assertion holds a.e. with a uniform margin, so the divided differences are strict by the integral formula.

\section{A barrier for spline interpolation}

Interpolate at the $n+m$ contacts in (A5) using the space with ordered basis
\[
 1,x,\ldots,x^{n-1},\quad (x-\tau_1)_+^{n-1},\ldots,(x-\tau_m)_+^{n-1}.
\]
Write $I$ for this interpolation operator, $L_i$ for the cardinal functions and, for $t\ge0$,
\[
 P_t(x)=\frac{(x-t)_+^{n-1}}{(n-1)!},\qquad S_t=P_t-I P_t .
\]

We recall the elementary determinant facts needed here. On nonnegative ordered nodes, the collocation matrix of
$1,x,\ldots,x^p,(x-u_1)_+^p,\ldots,(x-u_s)_+^p$
with strictly ordered nonnegative knots has all minors nonnegative. To see this, induct on $p$; for $p=0$ the matrix of steps (initial constant followed by threshold columns) has the assertion directly. For a selected minor, subtract successive rows, starting at the bottom. If the constant column occurs, expand along it; otherwise treat the first row also as a difference from zero at $x=0$. The remaining difference rows integrate the derivative columns on successive ordered intervals, and these columns belong to the preceding system up to positive factors. This proves the assertion by multilinearity. The full square determinant for nodes $x_0<\cdots<x_{p+s}$ is strictly positive if
$x_{j-1}<u_j<x_{j+p}$ for $1\le j\le s$. Indeed the intermediate derivative nodes $z_i\in(x_i,x_{i+1})$ can satisfy $z_{j-1}<u_j<z_{j+p-1}$ simultaneously on an open set: where present the extra lower and upper constraints on $z_i$ are $u_{i-p+1}<z_i<u_{i+1}$, compatible by the assumed inequalities. The step case is immediate. This proves invertibility here by (A5). The full determinant is also nonnegative if the first node is negative and all knots are nonnegative, by translating nodes and knots together (the polynomial basis change has determinant one).

For $0<b\le0.48$ suppose the knots exceed $b$. For $u>0$ put
\[
 \Psi(u,b)=\frac{n-1}{u+b}+
 \sum_{j=0}^{n-1}\left(\frac1{u+\xi_j}-\frac1{u+b}\right)_+ .
 \tag{A7}
\]
We prove that if
\[
 0\le d<b,\qquad d<k/\Psi(u,b)-u,
 \tag{A8}
\]
then for $0\le x\le d$ we have
\[
 \begin{aligned}
 0&\le (-1)^{i+k}L_i^{(k)}(x)\le |L_i^{(k)}(0)|,\\
 0&\le (-1)^{n+j+k} S_t^{(k)}(x)\le |S_t^{(k)}(0)|
 \quad (t\ge b,\ \tau_j<t<\tau_{j+1}).
 \end{aligned}
 \tag{A9}
\]
For $t\ge y_{n+m-1}$ the latter functions are zero on $x<b$. Sign at $x=0$ holds without (A8) for all $t>0$ off the knots by choosing $b$ smaller than $t$.

\subsection{The first polynomial piece}

For $L_i$ consider the homogeneous collocation conditions on all contacts other than $y_i$; for $S_t$ consider those on all contacts, inserting $t$ as an additional knot, distinct from the others. In either case there is one more column than row and full row rank by invertibility above. Denote by $z_1,\ldots,z_q$ the imposed zeros below $b$, so $q\le n-1$ by (A6), since at most $1+n/3$ nodes lie below $b$. On $x<b$ the spline is a polynomial of the form
\[
 \prod_{\nu=1}^q(x-z_\nu)\ Q(x-b),\qquad \deg Q\le n-1-q .
 \tag{A10}
\]
The coefficients of $Q$ alternate weakly. In fact in the variable $v=x-b$ the remaining collocation matrix on nodes $v\ge0$ uses the polynomial columns
\[
 \prod_{\nu=1}^q(v+b-z_\nu)\ v^i,\qquad 0\le i\le n-1-q,
\]
followed by the appropriately translated truncated powers. This matrix has nonnegative minors: the change from the ordinary polynomial columns is a product of rectangular bidiagonal matrices with nonnegative entries, one multiplication by $v+b-z_\nu$ at a time, with identity on the truncated-power columns. Apply Cauchy–Binet. The new matrix still has a one-dimensional nullspace, since we have simply imposed the first $q$ zero conditions exactly. The alternating vector of maximal minors therefore gives the claimed signs, allowing a common factor.

Thus (A10) is a sum of terms of the form
\[
 \prod_{\nu=1}^q(z_\nu-x)\ (b-x)^h
 \tag{A11}
\]
with coefficients all of one sign. For $L_i$ this sign, if nonzero, is $(-1)^i$: evaluate at $x<0$ using the cardinal determinant with row $i$ replaced by evaluation at $x$ and moved to the top. For $S_t$ the sign is $(-1)^{n+j}$: in the reduced matrix the positive coefficient of the extra truncated power is in column $n-q+j$ counting from zero, and (A10) contributes $(-1)^q$ upon passage to (A11).

\subsection{Differentiating the pieces}

For a nonconstant polynomial with real roots $z_i$ counted with multiplicity write $\psi(x)=\sum_i1/(z_i-x)$ to the left of all its roots. The first root of its $k$th derivative, if there is one, is at least $x+k/\psi(x)$. Here is the usual barrier argument. For a degree at least two take $0<h\le1/\psi(x)$, so $x+h$ is strictly left of all roots. Put $a_i=1/(z_i-x-h)$ and $b_i=1/(z_i-x)$. Then the derivative polynomial has barrier at $x+h$ equal to
\[
 \sum a_i-\frac{\sum a_i^2}{\sum a_i}\le\sum b_i .
\]
Indeed $\sum(a_i-b_i)=h\sum a_i b_i\le\sum a_i b_i/\sum b_i\le\sum a_i^2/\sum a_i$, the last by ordering since $a_i/b_i=1+h a_i$ is increasing in $a_i$. Iterate with the same step and use Rolle interlacing.

For every term (A11) its barrier at $-u$ is at most (A7) by (A6) and the degree cap. Thus under (A8) the derivatives of orders $k,k+1$ of these terms on $[0,d]$ have weak signs $(-1)^k,(-1)^{k+1}$, respectively (including constant and zero derivatives). This proves (A9). At zero the signs follow directly from (A11).

\section{The endpoint neighborhood}

Taylor integration and exactness on polynomials give
\[
 F^{(k)}(x)=\sum_i L_i^{(k)}(x)F(y_i)+
               \int_0^L S_t^{(k)}(x)F^{(n)}(t)\,dt.
 \tag{A12}
\]
For $k=n-1$ the integrand at $t=x$ is immaterial. At $x=0$ the corresponding triangle bound is an equality for $F=Z$ by (A5) and (A9), since the error kernel vanishes beyond the last contact. In particular
\[
 E_k=\sum_i|L_i^{(k)}(0)|+\sigma_n\int_0^L|S_t^{(k)}(0)|\,dt .
 \tag{A13}
\]
Thus if (A8) holds, all contact and $t\ge b$ terms of the triangle bound at $d$ are no larger than their counterparts at zero.

For $0<t<b$ use the full polynomial $(x-t)^{n-1}/(n-1)!$ in the interpolation formula for $P_t$. For $x=0,d$ this gives
\[
 \left|\ |S_t^{(k)}(x)|-\frac{(t-x)_+^{r-1}}{(r-1)!}\ \right|
 \le \sum_{y_i<t}|L_i^{(k)}(x)|\frac{(t-y_i)^{n-1}}{(n-1)!}.
\]
For $r=1$ the power means the indicator $t>x$. By (A3), (A9) and (A13) the integral of the right side is at most $D_k b^n/n!$. Hence $|F^{(k)}(d)|<E_k$ uniformly over (A2) as soon as (A8) and
\[
 2 b^k\frac{r!D_k}{n!}<1-(1-d/b)^r
 \tag{A14}
\]
hold. Here we used the difference of the leading integrals $[b^r-(b-d)^r]/r!$. If (A8), (A14) hold for $d=d_0>0$, they hold for every smaller positive $d$ upon multiplying $b,u$ by $d/d_0$. Indeed the barrier with all real roots capped at $b$ increases by at most the reciprocal scaling: (A7) is the sum over the capped $\xi_j$ minus $1/(u+b)$, and $\xi_{n-1}\ge b$ for the orders considered.

We need two auxiliary estimates with $b=0.70\,\alpha/(1+\alpha/2)$ and $u=0.08\,\alpha^2$. From the decreasing sum in (A7),
\[
 \Psi(u,b)\le
 \frac1u+\frac{n}{\sqrt{u(u+2)}}+
 \frac{n(1-\sqrt{2b}/\pi)}{u+b}.
\]
Indeed $\sum_{j=0}^{n-1}(u+\xi_j)^{-1}$ is bounded by its first term plus $n$ times the mean integral on $[0,\pi]$, evaluated by the half-angle substitution. At least $n\sqrt{2b}/\pi$ terms have $\xi_j<b$ by $1-\cos t\le t^2/2$. The last summand after multiplication by $\alpha/n$ is at most $1/0.70$: equivalently it suffices that
\[
 \sqrt\alpha\left(\frac{0.70}{2+\alpha}-0.08\right)
 \le \frac{0.70}{\pi}\sqrt{\frac{1.4}{1+\alpha/2}} .
\]
The left is at most $0.20$ by splitting at $\alpha=1/2$, and the right exceeds $0.21$. Thus
$\alpha\Psi/n\le1/(0.08k)+2.5+1/0.70$.

The Chebyshev derivative product gives
\[
 \frac{r!D_k}{n!}=\frac{n(n+1)\cdots(n+k-1)}{(2k-1)!!}
 \le\left(\frac{e(n+k/2)}{2k}\right)^k .\tag{A15}
\]
Use the arithmetic-geometric mean and $(2k-1)!!\ge(2k/e)^k$ by midpoint integration of $\log t$.

\section{Interior estimates on a Chebyshev interval}

For $0<d\le L/2$ put $c=\max(0,d-1)$, so $[c,c+2]\subset[0,L]$. Use $x=1+c-d=(1-d)_+$, and consider $f(x)=F(1+c-x)$ on $[-1,1]$. We need bounds for $|f^{(k)}(x)|/D_k$ at $0\le x\le1$.

We prove the nodal comparison used in~\cite[proof of Lemma 7.3]{Shadrin},
\[
 |f^{(k)}(x)|\le |T_n^{(k)}(x)|\quad
 \text{at }x=1\text{ and at zeros of }T_n^{(k+1)}.
 \tag{A16}
\]
The endpoint follows from~\cite[Theorem 1.3]{Shadrin}. For an interior node $\xi$ we have $1\le k\le n-2$. Put $p=T_n'$, so $p^{(k)}(\xi)=0$. Let $I$ interpolate at the $n-1$ roots $y_i$ of $p$ in degree at most $n-2$. Then
\[
 R(g)=(g-Ig)^{(k)}(\xi)
\]
kills all polynomials of degree less than $n$, since the interpolation error for each is a multiple of $p$.

Suppose $g^{(n)}\ge c>0$ almost everywhere. If $R(g)=0$, choose $b$ so that $h=g-Ig-bp$ satisfies $h^{(k-1)}(\xi)=0$. This is possible since $p^{(k-1)}(\xi)\ne0$ by strict interlacing. Also $h^{(k)}(\xi)=0$.
We count zeros of $u=h^{(k-1)}$. Since $h^{(n-1)}$ is strictly increasing, repeated application of Rolle's theorem shows that each lower derivative has only finitely many zeros. Between two consecutive zeros of a lower derivative, the next derivative takes both signs by the mean value theorem, so it has a sign-changing zero there. Starting with the $n-1$ interpolation zeros and iterating, we obtain $n-k$ distinct zeros of $u$, all sign-changing if $k\ge2$. For $k=1$ we simply take the $y_i$, none of which is $\xi$ since $p'(\xi)=0$ and the roots of $p$ are simple.

If $\xi$ is outside this list, $u(\xi)=u'(\xi)=0$ adds two zeros counted with multiplicity. If it is on the list, $u$ changes sign there. Then $u''(\xi)=0$ as well, since otherwise Taylor's formula would give the same sign on both sides. Here $k+1\le n-1$, so this derivative exists. Thus in either case the count is at least $n-k+2$. Applying Rolle's theorem $n-k$ times leaves at least two distinct zeros of $h^{(n-1)}$, since the only repetition counted had multiplicity at most three and $n-k\ge2$. This contradicts strict increase.

 Thus $R$ has a constant sign on this convex class. Testing on $(x-\xi)p(x)$ gives that sign as the sign of $k p^{(k-1)}(\xi)=k T_n^{(k)}(\xi)$.

The cardinal polynomial at $y_i$ is $q_i/p'(y_i)$, where $q_i(x)=p(x)/(x-y_i)$. Vary $y_i$ alone with the leading coefficient fixed. By the root monotonicity of §2,
\[
 0\le \frac{\partial\xi}{\partial y_i}
    =\frac{q_i^{(k)}(\xi)}{p^{(k+1)}(\xi)} .
\]
The denominator $p^{(k+1)}(\xi)$ has sign opposite to $p^{(k-1)}(\xi)$, since $\xi$ is an extremum between consecutive simple zeros. Also $p'(y_i)$ has sign opposite to $T_n(y_i)$. Hence each term of $(IT_n)^{(k)}(\xi)$ is zero or has the sign of $T_n^{(k)}(\xi)$. As $|T_n(y_i)|=1$, the data bound gives $|(If)^{(k)}(\xi)|\le |(IT_n)^{(k)}(\xi)|$. Applying the sign rule to $(1+\varepsilon)T_n\pm f$ and letting $\varepsilon\downarrow0$ gives $|R(f)|\le |R(T_n)|$. Adding the bounds proves (A16).

Suppose $r\ge2$. Write
\[
\begin{gathered}
B_s=\frac{D_{s+1}}{D_s}=\frac{n^2-s^2}{2s+1},\quad B=B_k,\quad t=B(1-x),\\
 Y(t)=f^{(k)}(x)/D_k,\quad Q(t)=T_n^{(k+1)}(x)/D_{k+1}.
\end{gathered}
\]
Let $t_j$ be the $r-1$ positive simple roots of $Q$ and $Q_j(t)=Q(t)/(1-t/t_j)$. Interpolation at $0,t_1,\dots,t_{r-1}$ gives
\[
 |Y(t)|\le (1+t/r)|Q(t)|
       +\frac{2t}{2k+1}\sum_j\frac{|Q_j(t)|}{t_j}.
 \tag{A17}
\]
Indeed the cardinal at zero is $Q$. For the other terms put $V=T_n^{(k)}(x)/D_k$, so $V'=-Q$ in the $t$ coordinate. The differentiated Chebyshev equation
\[
 (1-x^2)Z''-(2s+1)x Z'+(n^2-s^2)Z=0,\qquad Z=T_n^{(s)}
 \tag{A18}
\]
in $x$ gives $V(t_j)=t_j(2-t_j/B)Q'(t_j)/(2k+1)$. Using (A16) bounds the corresponding cardinal contributions by $t(2-t_j/B)|Q_j(t)|/((2k+1)t_j)$. The divided-difference remainder is bounded by the absolute value of the one for $V$, since $|Y^{(r)}|\le|V^{(r)}|$ a.e., with $V^{(r)}$ constant. The remainder for $V$ is $-tQ(t)/r$ by the leading coefficient. These facts prove (A17).

\section{The integral in the comparison of constants}

Write $\ell(t)=1-\log4+\log((1-t^2)/(t\cot(\pi t/2)))$.
We have $\int_0^1\ell=0$ by direct integration. The Euler products for sine and cosine yield
\[
 \ell(t)=1+\log(\pi/8)+
 \sum_{j\ge1}\log\frac{1-t^2/(2j)^2}{1-t^2/(2j+1)^2}
 =1+\log(\pi/8)-\sum_{i\ge1}a_i t^{2i},\qquad a_i>0 .
\]
These series converge absolutely through $t=1$, where $\ell(1)=1-\log\pi$. Thus
\[
 \frac{\int_0^\alpha\ell(t)\,dt}{\alpha(1-\alpha^2)}
 =\sum_{i\ge1}\frac{a_i}{2i+1}
   (1+\alpha^2+\cdots+\alpha^{2i-2})
 \le\sum_{i\ge1}\frac{i a_i}{2i+1}
 =-\ell(1)/2 .
\]

\Needspace{10\baselineskip}
\section*{Appendix B. The penultimate derivative}
\setcounter{section}{0}
\renewcommand{\theHsection}{B.\arabic{section}}
\renewcommand{\thesection}{B.\arabic{section}}

\section{Normalization and averaged derivatives}

For $k=n-1$ and $\sigma>0$ we prove
\[
m_{n-1}(x,\sigma)<m_{n-1}(-1,\sigma)=m_{n-1}(1,\sigma)\qquad(-1<x<1).
\tag{B1}
\]
By an affine change of variable work on $[0,L]$ with
\[
L=2\max\{1,(\sigma/\sigma_n)^{1/n}\},\qquad
S=\sigma (2/L)^n .
\]
The function $F(t)=f(-1+2t/L)$ has $\|F\|_\infty\le1$ and $\|F^{(n)}\|_\infty\le S$; the change is bijective and all penultimate derivatives scale by $(2/L)^{n-1}$. Thus
\[
L\ge2,\qquad 0<S\le\sigma_n,\qquad
\text{either }L=2\text{ or }S=\sigma_n.
\]
Write $E=\sup |F^{(n-1)}(0)|$ in this normalized class. It suffices by reflection to compare with $|F^{(n-1)}(d)|$ for $0<d\le L/2$.

For $n$ distinct nodes $y_i$ in the interval, let $U=\sum_i W_i y_i$ with $(W_i)$ uniform on the simplex $W_i\ge0,\ \sum_i W_i=1$. By the Hermite–Genocchi divided difference formula,
\[
\mathbb E F^{(n-1)}(U)=(n-1)!\sum_i
\frac{F(y_i)}{\prod_{j\ne i}(y_i-y_j)}.
\tag{B2}
\]
Its absolute value is bounded by substituting alternating $\pm1$ at the ordered nodes, since the denominators alternate. Write $T_j(\cos\theta)=\cos j\theta$.

For $y_i=1-\cos(i\pi/n)$, $0\le i\le n-1$, the alternating data come from $T_n(1-t)$, whose penultimate derivative is $(-1)^{n-1}\sigma_n(1-t)$. Since $\mathbb E U=1-1/n$, (B2) and Lipschitz continuity give
\[
|F^{(n-1)}(0)|\le \sigma_n/n+S(1-1/n)\le\sigma_n.
\tag{B3}
\]
In particular $E$ is finite. It is attained by compactness: the $n$ initial Taylor coefficients are bounded using values at any fixed $n$ distinct nodes and the bounded integral remainder, so a maximizing sequence is precompact in $C^{n-1}$ and the limiting penultimate derivative is still $S$-Lipschitz.

\section{Strict endpoint neighborhood by displacing a dual kernel}

Embed $W^{n,\infty}[0,L]$ by $F\mapsto(F,F^{(n)}/S)$ into the maximum-norm product $C[0,L]\oplus_\infty L^\infty[0,L]$. On its image the linear functional $F\mapsto F^{(n-1)}(0)$ has norm $E$. Extend by Hahn–Banach with this norm. The first component of the extension is a signed Borel measure $\mu$ by Riesz representation, the second is a bounded functional $\Lambda$, and $\|\mu\|_{\rm TV}+\|\Lambda\|=E$.

Testing polynomials gives $\int y^j\,d\mu=0$ for $0\le j<n-1$ and $\int y^{n-1}\,d\mu=(n-1)!$. Thus
\[
\mu([0,L])=0,\qquad
\int_{[0,L]}\frac{(y-t)^{n-1}}{(n-1)!}\,d\mu(y)=1
\quad\text{for all }t.
\]
Set
\[
K(t)=\int_{[t,L]}\frac{(y-t)^{n-1}}{(n-1)!}\,d\mu(y).
\]
Taylor integration shows that
\[
F^{(n-1)}(0)=\int F\,d\mu-\int_0^L K(t)F^{(n)}(t)\,dt,
\qquad
E=\|\mu\|_{\rm TV}+S\int_0^L |K(t)|\,dt .
\tag{B4}
\]
Indeed every $g\in L^\infty$ occurs as $F^{(n)}/S$ for some function in the linear space, so the formula identifies $\Lambda$ on the entire second component. In particular no countable-additivity assumption on the dual of $L^\infty$ is needed. As $K$ is continuous with $K(0)=1$, we have $\|\mu\|_{\rm TV}<E$.

Move the derivative evaluation to $d$. In (B4) the kernel $K$ is replaced by $K-\mathbf1_{[0,d]}$. Moreover,
\[
|1-K(t)|=
\left|\int_{[0,t)}\frac{(y-t)^{n-1}}{(n-1)!}\,d\mu(y)\right|
\le \frac{\|\mu\|_{\rm TV}}{2}\frac{t^{n-1}}{(n-1)!}.
\]
The factor $1/2$ follows because the integrand has one sign there and both Jordan masses equal $\|\mu\|_{\rm TV}/2$. Since $|K-1|-|K|\le2|1-K|-1$, every admissible function satisfies
\[
|F^{(n-1)}(d)|
\le E+S\left(-d+\|\mu\|_{\rm TV}\frac{d^n}{n!}\right)<E
\qquad (0<d\le1/2),
\tag{B5}
\]
using $\|\mu\|_{\rm TV}<E\le 2^{n-1}n!$ from (B3). The bound is uniform over $F$.

\section{Interior bound and endpoint test functions}

Suppose $1/2\le d\le L/2$. Let $a=\max(0,d-1)$. Then $[a,a+2]\subset [0,L]$, and $d-a\in[1/2,1]$. Apply (B2) to the $n$ nodes
\[
y_i=a+1-\cos(i\pi/(n-1)),\qquad i=0,\ldots,n-1 .
\]
The alternating data now come from $T_{n-1}(1+a-t)$ with constant derivative of order $n-1$ of magnitude $\sigma_n/(2n)$. The centered variable $Z=U-a-1$ is symmetric. By Lipschitz continuity, and since $\mathbb E|Z+v|$ is even and convex in $v$,
\[
|F^{(n-1)}(d)|\le\frac{\sigma_n}{2n}+S\mathbb E|U-d|
\le \frac{\sigma_n}{2n}+S A_n,\qquad
A_n=\mathbb E|Z+1/2|=\frac12+\mathbb E(|Z|-1/2)_+ .
\tag{B6}
\]
We claim
\[
\frac1{2n}+A_n<2^{2/n-1}\le1.
\tag{B7}
\]

Indeed for $n\ge4$, write $p_j=\sum_{i=0}^{n-1}\cos^j(i\pi/(n-1))$. Then $p_1=p_3=0$, $p_2=(n+1)/2$ and $p_4=(3n+5)/8$ by summing cosines. The simplex moment formula gives
\[
\mathbb E Z^4=\frac{24(p_2^2/8+p_4/4)}{n(n+1)(n+2)(n+3)}
=\frac3{4n(n+1)}.
\]
For example the general moment is $j!/[n(n+1)\cdots(n+j-1)]$ times the coefficient of $u^j$ in $\exp(\sum_{\ell\ge1} p_\ell u^\ell/\ell)$, by expanding the multinomial and using
$\mathbb E \prod W_i^{b_i}=(n-1)!\prod b_i!/(n+j-1)!$ when $\sum b_i=j$. By $(z-1/2)_+\le27z^4/32$ for $z\ge0$,
\[
\frac1{2n}+A_n\le\frac12+\frac1n
\left(\frac12+\frac{81}{128(n+1)}\right)
<\frac12+\frac{\log 2}{n}<2^{2/n-1}
\]
(the middle comparison uses $\log 2>2/3$). For $n=3$ we have $\mathbb E Z^2=1/6$, so $(z-1/2)_+\le z^2/2$ yields $1/(2n)+A_n\le3/4<2^{-1/3}$. For $n=2$, $Z$ is uniform on $[-1,1]$ and $1/4+A_2=7/8$. This proves (B7).

Finally we compare (B6) with $E$ in each regime.

When $L=2$, take $(1-b)T_{n-1}(1-t)+b T_n(1-t)$ with $b=S/\sigma_n$. Its derivative of order $n$ has magnitude $S$, and the two endpoint derivatives of order $n-1$ have the same sign. Thus
\[
E\ge \sigma_n/(2n)+S(1-1/(2n))>\sigma_n/(2n)+S A_n .
\]

When $S=\sigma_n$, take
\[
F(t)=2(1-ct)_+^n-1,\qquad c=2^{1-2/n}.
\]
This maps the half-line into $[-1,1]$, belongs to $W^{n,\infty}$, and satisfies $\|F^{(n)}\|_\infty=2n!c^n=S$. Consequently
\[
E\ge 2n!c^{n-1}=S\,2^{2/n-1}>\sigma_n/(2n)+S A_n .
\]
This elementary lower test is the penultimate case of the kind of lower bound credited to Stechkin in Shadrin~\cite[\S10, p.~23]{Shadrin}. No sharp half-line constant is assumed.

Together with (B5) this proves (B1).

\Needspace{10\baselineskip}
\section*{Appendix C. The second terminal order}
\setcounter{section}{0}
\renewcommand{\theHsection}{C.\arabic{section}}
\renewcommand{\thesection}{C.\arabic{section}}

\section{Reduction and a stationary interior bound}

Here $n\ge4$, $k=n-2$ and $\sigma>0$. We prove strict comparison at every interior point. We use the same endpoint dual device as in Appendix B, but the perturbation now works only at a stationary point and the size of the dual measure must be bounded using a putative interior maximum.

Rescale to $[0,L]$ by $F(t)=f(-1+2t/L)$, with
\[
L=2\max\{1,(\sigma/\sigma_n)^{1/n}\},\qquad S=\sigma(2/L)^n .
\]
Now $\|F\|_\infty\le1$, $\|F^{(n)}\|_\infty\le S$, where $L\ge2$, $0<S\le\sigma_n$, and either $L=2$ or $S=\sigma_n$. All $k$th derivatives scale by the same positive factor. Use real functions; a phased real part at the evaluation point gives the same suprema for complex functions.

Let $E=\sup |F^{(k)}(0)|$ and $M=\sup\|F^{(k)}\|_\infty$. These suprema, and the pointwise ones, are attained by compactness in $C^{n-1}$: the bounded integral Taylor remainder and values at $n$ fixed points bound the initial Taylor coefficients, while $F^{(n-1)}$ is $S$-Lipschitz and remains so in the limit. If the assertion were false, some global maximizer would attain $M$ at an interior point. Indeed if $M>E$ this is necessary, and if $M=E$ use pointwise attainment at a point of equality. Reflecting and adjusting the sign, suppose
\[
0<d\le L/2,\qquad F^{(k)}(d)=M\ge E>0,\qquad F^{(k+1)}(d)=0.
\tag{C1}
\]
Stationarity holds since $k=n-2$ and $F\in C^{n-1,1}$.

Write $a=\max(0,d-1)$ and $b=1+a-d=(1-d)_+$. Then $[a,a+2]\subset[0,L]$. Use the $k+1$ nodes $y_j=1+a-\cos(j\pi/k)$, $0\le j\le k$, and their random convex combination $U=\sum_j W_j y_j$, where $W$ is uniform on the simplex of nonnegative weights summing to one. By the Hermite–Genocchi formula
\[
\left|\mathbb E F^{(k)}(U)\right|=
\left| k!\sum_j\frac{F(y_j)}{\prod_{i\ne j}(y_j-y_i)}\right|
\le 2^{k-1}k!=\frac{\sigma_n}{4n(n-1)}.
\]
The bound follows by substituting alternating values from $T_k(1+a-t)$, $T_j(\cos\theta)=\cos j\theta$. Also $\mathbb E U=1+a$ and
\[
\operatorname{Var}U=\frac{\sum_{j=0}^k\cos^2(j\pi/k)}{(k+1)(k+2)}=\frac1{2(n-1)}
\]
by the simplex moments $\mathbb E W_i W_j=(1+\mathbf1_{i=j})/((k+1)(k+2))$ and $k\ge2$. Taylor's theorem at the stationary point gives
\[
E\le M\le\frac{\sigma_n}{4n(n-1)}+
S\left(\frac{b^2}{2}+\frac1{4(n-1)}\right).
\tag{C2}
\]

\section{\texorpdfstring{The range $d\ge1/2$}{Distance at least one half}}

In this range $b\le1/2$. Put
\[
c_n=\frac1{4n(n-1)},\qquad
C_n=c_n+\frac1{4(n-1)}=\frac{n+1}{4n(n-1)} .
\]
We use the strict comparison
\[
\frac18+C_n <\frac18\,2^{4/n}\le \frac14
\qquad(n\ge4).
\tag{C3}
\]
Indeed $\log 2>2/3$ and $e^t>1+t+t^2/2$ for $t>0$ give
$n(2^{4/n}-1)>8/3+32/(9n)>2(n+1)/(n-1)$, the last inequality being $6n^2-10n-32>0$.

For $S=\sigma_n$ take $F_0(t)=2(1-ct)_+^n-1$ with $c=2^{1-2/n}$. It satisfies the bounds as $\|F_0^{(n)}\|_\infty=2n!c^n=\sigma_n$. This standard lower test (compare the Stechkin bound in Shadrin~\cite[\S10]{Shadrin}) gives
\[
E\ge |F_0^{(k)}(0)|=\sigma_n/(2c^2)=\sigma_n 2^{4/n}/8>M
\]
by (C2)–(C3). For $L=2$, instead take
\[
(1-S/\sigma_n)T_k(1-t)+(S/\sigma_n)T_n(1-t).
\]
Its two $k$th derivatives at $0$ have matching signs. The Chebyshev coefficients yield
$T_n^{(n-2)}(1)/\sigma_n=(2n-3)/(4(n-1))>1/4$.
Consequently
\[
E\ge c_n\sigma_n+S\left(\frac{2n-3}{4(n-1)}-c_n\right)>M
\]
by (C2)–(C3). Both cases contradict (C1).

\section{\texorpdfstring{The range $0<d\le1/2$}{Distance at most one half}}

Embed $W^{n,\infty}[0,L]$ by $G\mapsto(G,G^{(n)}/S)$ in $C[0,L]\oplus_\infty L^\infty[0,L]$. On the image the linear functional $G\mapsto G^{(k)}(0)$ has norm $E$. A norm-preserving Hahn–Banach extension has first component a signed measure $\mu$ and second component $\Lambda$, with $\|\mu\|_{\rm TV}+\|\Lambda\|=E$. Testing polynomials gives
\[
\int y^j\,d\mu(y)=k!\mathbf1_{\{j=k\}}\quad(0\le j<n),\qquad
\int \frac{(y-t)^{n-1}}{(n-1)!}\,d\mu(y)=-t .
\]
In particular both Jordan masses equal $\|\mu\|_{\rm TV}/2$. Write
\[
K(t)=\int_{[t,L]}\frac{(y-t)^{n-1}}{(n-1)!}\,d\mu(y).
\]
Taylor integration and the fact that $G^{(n)}/S$ ranges over all of $L^\infty$ in this linear space identify $\Lambda$ as integration against $-SK(t)\,dt$. Thus
\[
G^{(k)}(0)=\int G\,d\mu-\int_0^L K G^{(n)},\qquad
E=\|\mu\|_{\rm TV}+S\int_0^L |K| .
\]
The moment identity gives
\[
|K(t)+t|\le\frac{\|\mu\|_{\rm TV}}{2}\frac{t^{n-1}}{(n-1)!}
\]
by bounding the omitted portion $y<t$, whose integrand has one sign.

By stationarity, $F^{(k)}(d)=F^{(k)}(0)-\int_0^d tF^{(n)}(t)\,dt$. The kernel in the formula for $F^{(k)}(0)$ is therefore replaced by $K+t\mathbf1_{[0,d]}$. Since $|K+t|-|K|\le2|K+t|-t$, we get
\[
M\le E+S\left(-\frac{d^2}{2}+\|\mu\|_{\rm TV}\frac{d^n}{n!}\right).
\tag{C4}
\]

Finally (C2) implies
\[
\frac{\|\mu\|_{\rm TV}}{\sigma_n}(2d)^{n-2}
\le\frac E{\sigma_n}(2d)^{n-2}
\le\left(C_n+\frac{(1-d)^2}{2}\right)(2d)^{n-2}
\le C_n+\frac18<\frac14.
\]
The product increases on $[0,1/2]$, since $d^{n-2}(1-d)^2$ is increasing up to $(n-2)/n\ge1/2$; the final comparison is (C3), including $n=4$. As $\sigma_n/n!=2^{n-1}$, this makes the parenthesis in (C4) strictly negative. This contradiction completes the proof.

\Needspace{10\baselineskip}
\section*{Appendix D. The third terminal order}
\setcounter{section}{0}
\renewcommand{\theHsection}{D.\arabic{section}}
\renewcommand{\thesection}{D.\arabic{section}}

\section{Stationarity}

For $n\ge5$, $k=n-3$ and $\sigma\ge\sigma_n$ we prove strict comparison. Shadrin~\cite[Theorem 1.5]{Shadrin} already gives endpoint maximality for this order when $5\le n\le9$.

Set $L=2(\sigma/\sigma_n)^{1/n}\ge2$. Under $F(t)=f(-1+2t/L)$ the class becomes
\[
\|F\|_\infty\le1,\qquad \|F^{(n)}\|_\infty\le \sigma_n\quad\text{on }[0,L],
\]
and all derivatives of the given order scale by the same positive factor. In this class put
\[
g=F^{(k)}/\sigma_n,\qquad
E=\sup |g(0)|,\qquad M=\sup\|g\|_\infty.
\]
The class is compact in $C^{n-1}$: interpolate at $n$ fixed points after removing the bounded integral Taylor remainder to bound all initial Taylor coefficients, and use the common Lipschitz bound on order $n-1$, which passes to limits. If the assertion fails, by compactness there is an interior point attaining $M$: this is immediate if $M>E$, and if $M=E$ use the pointwise supremum at a point of equality. Adjust signs and reflect so
\[
g(d)=M\ge E>0,\qquad g'(d)=0,\qquad 0<d\le L/2 .
\tag{D1}
\]
Write
\[
a=\max(0,d-1),\quad x=1+a-d=(1-d)_+,\quad
A=-g''(d),\quad Z=-g'''=-F^{(n)}/\sigma_n .
\]
Thus $0\le x\le1$, $|Z|\le1$ a.e., and $[a,a+2]\subset[0,L]$.

\section{Interior bound from three averages}

We first work with $n\ge16$. For $j=0,1,2$, let $Y_j$ be a random convex combination, with uniform simplex weights, of the $k+j+1$ points
\[
1+a-\cos(i\pi/(k+j)),\qquad 0\le i\le k+j.
\]
The Hermite–Genocchi divided difference formula and alternating signs of the denominators give
\[
|\mathbb E g^{(j)}(Y_j)|\le c_j,\qquad
(c_0,c_1,c_2)=\left(\frac1{8n(n-1)(n-2)},\frac1{4n(n-1)},\frac1{2n}\right).
\tag{D2}
\]
Indeed the alternating samples of $T_{k+j}(1+a-t)$ maximize the absolute divided difference, giving $2^{k+j-1}(k+j)!/\sigma_n$ after normalization. Here $T_i(\cos\theta)=\cos(i\theta)$.

Let $U_j=Y_j-1-a$. These variables are symmetric, and with $m=k+j$ we have
\[
v_j=\mathbb E U_j^2=\frac1{2(m+1)},\qquad
\mathbb E U_j^4=\frac{3}{4(m+1)(m+2)}\le3v_j^2.
\]
To verify the moments, put $p_\ell=\sum_{i=0}^m \cos^\ell(i\pi/m)$. Then $p_1=p_3=0$, $p_2=(m+2)/2$, $p_4=(3m+8)/8$. By multinomial expansion and integration of monomials over the simplex, the moment of order $r$ is $r!m!/(m+r)!$ times the degree-$r$ coefficient of $\exp(\sum_{\ell\ge1}p_\ell z^\ell/\ell)$ for even $r$, as claimed.

Let $\lambda,\beta\ge0$ satisfy $\lambda x+\beta=(x^2+v_0)/2$. We claim
\[
\begin{aligned}
M\le {}& c_0+\lambda c_1+\beta c_2+
\int_0^x\left|\frac{v^2+v_0}2-\lambda v-\beta\right|\,dv\\
&+\frac{\sqrt3}{6}v_0^{3/2}+\frac{\lambda v_1}2+\beta\sqrt{v_2}.
\end{aligned}
\tag{D3}
\]
For a point $y$ use signed integrals
$I_i(y)=\int_d^y (y-t)^i Z(t)\,dt/i!$, $i=0,1,2$. Then Taylor's formula gives
\[
g(y)=M-A(y-d)^2/2-I_2(y),\quad
g'(y)=-A(y-d)-I_1(y),\quad
g''(y)=-A-I_0(y).
\]
Taking expectations at $Y_0,Y_1,Y_2$, respectively, eliminates $A$:
\[
M=\mathbb E g(Y_0)-\lambda\mathbb E g'(Y_1)-\beta\mathbb E g''(Y_2)
 +\mathbb E I_2(Y_0)-\lambda\mathbb E I_1(Y_1)-\beta\mathbb E I_0(Y_2).
\]
Split each integral at the common center $1+a$. From $d$ to the center the averaged combined kernel, with $v=1+a-t$, gives the integral on the right of (D3) after taking absolute values. The remaining integrals are bounded by $\mathbb E |U_0|^3/6+\lambda v_1/2+\beta\mathbb E |U_2|$. Cauchy–Schwarz proves (D3).

For $x\le1/2$, choose $\lambda=x/2,\ \beta=v_0/2$. The integral is $x^3/12$. The resulting upper bound increases with $x$ and decreases with $n$, and at $x=1/2,n=16$ is less than $0.0206<1/48$. But $E\ge1/48$ by the trial $2(1-2^{1-2/n}t)_+^n-1$. This is impossible under (D1).

For $x\ge1/2$, choose $\lambda=(x^2+v_0)/(2x)$ and $\beta=0$. The two roots in the integral are $v_0/x\le x$ and $x$, giving
\[
\int_0^x\left|\frac{v^2+v_0}2-\lambda v\right|\,dv
=\frac{x^3}{12}-\frac{xv_0}4+\frac{v_0^2}{2x}-\frac{v_0^3}{6x^3}.
\]
Using $v_1\le v_0$, $1/2\le x\le1$, (D3) yields
\[
E\le M\le x^3/12+D_n,\qquad
D_n=c_0+\frac{\sqrt3}{6}v_0^{3/2}+\frac32v_0^2+(1/2+v_0)c_1.
\tag{D4}
\]

\section{A half-line lower test and the numerical ranges}

For $n\ge16$ we have
\[
E\ge B_n:=\frac{(6n)^{3/n}}{48}\left(1-\frac9{4n}\right).
\tag{D5}
\]
To see this, put $u=2^{1/n}$, $v=2^{1/(n-1)}$, and
\[
H=2(v-1)\left(\frac{u-1}{v-1}\right)^n,\qquad h=(2^{2-n}/H)^{1/n}.
\]
Consider $2^{n-1}[2(h-t)_+^n-(hu-t)_+^n]$ on the half-line. Its $n$th derivative has absolute value at most $\sigma_n$. It is zero at $0$ and beyond $hu$, and decreases to its minimum at $h(v-u)/(v-1)$ before increasing to zero. That minimum is $-2^{n-1}h^n H=-2$. Adding one makes it admissible. Thus
\[
E\ge h^3(2-u^3)/6 .
\]
Convexity of $2^t$ gives $(u-1)/(v-1)\le(n-1)/n$, so
\[
n H\le \frac{2n}{n-1}(\log 2)2^{1/(n-1)}e^{-1}<\frac23
\]
(use $2^{1/15}<21/20$, $\log2<7/10$). Likewise $2^{3/n}\le1+9/(4n)$ by convexity, checking the upper endpoint $1/n=1/16$. This proves (D5).

The Python code in the archived
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/r411-karlin-endpoint/N-MINUS-THREE.md}{\texttt{N-MINUS-THREE.md}}~\cite{Archive}
checks the eight ranges of §§D.3--D.4 and the eleven spline certificates of §D.5 using exact rationals. Run the code with assertions enabled.

Here is a rational table to be used also in the next section. For the indicated $n$ ranges choose $h_0,b,D,B$ by the following entries, with each column divided by its heading multiplier. All rows satisfy
\[
D_n\le D,\qquad B_n\ge B,\qquad h_0^3/12+D<B.
\tag{D6}
\]

\begin{center}\small\begin{tabular}{rrrrr}\hline
$n$ & $10^3 h_0$ & $10^3 b$ & $10^5 D$ & $10^5 B$\\\hline
16 & 765 & 468 & 446 & 4213\\
17 & 760 & 470 & 395 & 4088\\
18–19 & 750 & 472 & 352 & 3879\\
20–22 & 735 & 475 & 286 & 3639\\
23–28 & 710 & 478 & 219 & 3317\\
29–40 & 680 & 482 & 141 & 2965\\
41–64 & 650 & 487 & 75 & 2656\\
$\ge65$ & 625 & 492 & 33 & 2083\\
\hline\end{tabular}\end{center}

These checks reduce to rational arithmetic: $D_n$ decreases, and $B_n$ decreases to $1/48$ by logarithmic differentiation, since $3(1-\log(6n))+(9/4)/(1-9/(4n))<0$. Thus check $D$ at the first $n$ by squaring the square-root comparison, and $B$ at the last finite $n$ by raising the positive comparison to power $n$.

By (D4)–(D6), (D1) forces $x>h_0$. Hence $d=1-x<b<1/2$ and $a=0$.

\section{The endpoint perturbation and its sign}

By Hahn–Banach on the image of $F\mapsto(F,F^{(n)}/\sigma_n)$ in $C[0,L]\oplus_\infty L^\infty[0,L]$, extend the endpoint functional $F^{(k)}(0)/\sigma_n$ with its norm $E$. Write the first component as integration against a signed measure $\nu$, with $m=\|\nu\|_{\rm TV}$. Polynomial testing gives
\[
\int y^i\,d\nu(y)=\frac{k!}{\sigma_n}\mathbf1_{\{i=k\}}\quad(0\le i<n).
\]
Define $K(t)=\sigma_n\int_{[t,L]}(y-t)^{n-1}\,d\nu(y)/(n-1)!$. Taylor integration gives
\[
g(0)=\int F\,d\nu+\int_0^L K(t)Z(t)\,dt,\qquad E=m+\int_0^L |K(t)|\,dt .
\tag{D7}
\]
Indeed the formula identifies the second component on the entire $L^\infty$ since every element is an $n$th derivative divided by $\sigma_n$ on this linear space. The full polynomial moment gives $t^2/2$ before omitting $y<t$, and each Jordan mass is $m/2$, so
\[
\left|K(t)-t^2/2\right|\le \frac{\sigma_n m\,t^{n-1}}{2(n-1)!}
=\frac{t^2}2\epsilon(t),\qquad \epsilon(t)=4nm(2t)^{n-3}.
\tag{D8}
\]
Integrating on $[0,1/2]$ yields $E\ge m+1/48-m/4$, hence
\[
m\le\frac43\left(\frac{x^3}{12}+D-\frac1{48}\right)
\tag{D9}
\]
by (D4).

To handle the extra derivative not fixed by stationarity, write $Y=Y_1$, $\eta=\mathbb E(d-Y)_+$, and set
\[
H_1(t)=
\begin{cases}
\mathbb E(t-Y)_+/x,&0\le t<d,\\
\mathbb E(Y-t)_+/x,&d\le t\le L .
\end{cases}
\]
Since $x=1-d$, Taylor's formulas in Section D.2 give
\[
A=-\mathbb E g'(Y)/x-\int_0^L H_1(t) Z(t)\,dt,\qquad
M=g(0)+Ad^2/2-\int_0^d(t^2/2)Z(t)\,dt .
\]
In (D7) the kernel is therefore replaced by $K-W$, where
\[
W(t)=(t^2/2)\mathbf1_{\{t<d\}}+(d^2/2)H_1(t).
\]
In particular
\[
M-E\le\frac{d^2}{2x}c_1+\int_0^L (|K-W|-|K|).
\tag{D10}
\]

Here are explicit sign estimates for that last integrand:

\begin{itemize}
\item For $t<d$ it is at most $-t^2/2+d^2\epsilon(t)+(d^2/2)H_1(t)$ by (D8).
\item For $d\le t\le b$ it is at most $-(d^2/2)H_1(t)+d^2(\epsilon(t)+\eta/x)$. Indeed $H_1(t)\le1+\eta/x$. When $\epsilon(t)\le1$, $K(t)\ge (d^2/2)(1-\epsilon(t))$ and the integrand is $-W+2(W-K)_+$. For $\epsilon(t)>1$ the bound follows from the triangle inequality.
\item For $t>b$ it is at most $(d^2/2)H_1(t)$.
\end{itemize}

We have
\[
x\int_0^L H_1=\frac{x^2+v_1}{2},\quad
2x\int_d^b H_1\ge x^2-(1-b)^2,\quad
\eta\le\frac{v_1}{4x}.
\]
The second estimate uses $\mathbb E (Y-t)_+\ge1-t$ and the last uses $(z-x)_+\le z^2/(4x)$. Thus $2(b-d)\eta\le v_1/4$, since $b-d\le bx$ and $b<1/2$. Inserting into (D10) gives
\[
\frac{2x}{d^2}(M-E)\le
 c_1+\frac{3v_1}4+(1-b)^2-\frac{x^2}6-\frac x3+
 \frac{4xmn}{n-2}(2b)^{n-2}.
\tag{D11}
\]

For the current table row let $N$ be its smallest $n$. By (D9), and monotonicity in $n$ of $c_1,v_1,n(2b)^{n-2}/(n-2)$, the right side of (D11) is at most $-P(x)$, where
\[
P(x)=\frac{x^2}6+\frac x3-\frac1{4N(N-1)}-\frac3{8(N-1)}-(1-b)^2
-\frac{16xN(2b)^{N-2}}{3(N-2)}
\left(\frac{x^3}{12}+D-\frac1{48}\right).
\]
This polynomial has form $-Cx^4+x^2/6+C'x-C''$ with $C,C'>0$; its derivative has exactly one positive zero, so its minimum on $[h_0,1]$ is at an endpoint. In every row $P(h_0),P(1)>1/250$, by direct substitution. This contradicts (D1) and proves the theorem for $n\ge16$.

\section{One finite-range lemma}

For $5\le n\le15$, under (D1) apply Shadrin~\cite[Proposition 2.5 and Corollary 7.2]{Shadrin} to $F(1+a-\cdot)$ on $[-1,1]$ with highest-derivative cap $\sigma_n$. We have $2\le k=n-3\le n-2$, and the evaluation is at $x\in[0,1]$, a stationary point of the $k$th derivative. Up to the largest zero of $T_n^{(k+1)}$ use the central bound $3/(2k+1)$ in units of $T_n^{(k)}(1)$; beyond it use the stationary bound
\[
\frac{n-1}{(k+1)(n-1+k)}
\left(4+\frac{2(k+1)}{n-k-1}\right)^{k/n}
\]
in the same units (see also (6.4), p. 15). As $T_n^{(n-3)}(1)/\sigma_n=(2n-5)/(12(n-1))$, this says
\[
M\le Q_n:=\max\left\{\frac1{4(n-1)},
\frac{2n-5}{24(n-2)^2}(n+2)^{(n-3)/n}\right\}.
\]

\begin{lemma} For $5\le n\le15$ there is a triple $0<r<s<t$ such that
\[
V(y)=2^{n-1}\left(2(r-y)_+^n-2(s-y)_+^n+(t-y)_+^n\right)
\]
has oscillation $<2$ on the nonnegative half-line and $(2r^3-2s^3+t^3)/6>Q_n$.

\end{lemma}
\begin{proof} The eleven triples, multiplied by $10^6$ and in increasing order of $n$, are listed below.
\begin{center}\small\begin{tabular}{rrrr}\hline $n$ & $10^6r$ & $10^6s$ & $10^6t$\\\hline
5 & 1201679 & 1600230 & 1743076\\
6 & 1108590 & 1410755 & 1515416\\
7 & 1036410 & 1275793 & 1356731\\
8 & 979369 & 1175471 & 1240596\\
9 & 933372 & 1098239 & 1152236\\
10 & 895568 & 1037044 & 1082871\\
11 & 863985 & 987409 & 1027029\\
12 & 837217 & 946358 & 981133\\
13 & 814245 & 911848 & 942750\\
14 & 794310 & 882426 & 910175\\
15 & 776847 & 857044 & 882181\\
\hline\end{tabular}\end{center}
 For a certificate divide each of $[0,r]$, $[r,s]$, $[s,t]$ into $32$ equal parts. On a part $[u,w]$ the degree-$n$ Bernstein coefficients of $(z-y)_+^n$ for $z=r,s,t$ are zero if $z\le u$, and are $(z-u)^{n-j}(z-w)^j$ for $0\le j\le n$ if $z\ge w$, by the binomial theorem. No $z$ lies strictly inside a part. Thus on each part $V$ is a convex combination of the corresponding combined coefficients, and beyond $t$ it is zero. These rational checks give a global range less than $2$ including zero; the remaining comparison follows by raising positive quantities to exponent $n$. \end{proof}

The $n$th derivative of $V$ has absolute value at most $\sigma_n$, so a constant shift gives an admissible function. Its endpoint $k$th derivative has normalized magnitude $(2r^3-2s^3+t^3)/6$. Thus $E>Q_n$, contradicting (D1). This completes the proof.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean theorem \texttt{karlin\_interval} verifies (1) for the real $C^{n-1,1}$ representatives on the closed interval, including the zero cap. The result \texttt{karlin\_interval\_strict\_ranges} verifies strict inequality between the interior and endpoint suprema in (2) and in the ranges of Appendices B--D. The formal proof establishes the small caps and low orders internally. It uses its own estimates and does not check the individual inequalities of §§2--7, the appendices or the Python programs.

The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/d8a1da69dafee3ab6cb0a62230b5ae15d70af22d/formalization/R411-SCOPE.md}{formalization notes} give the precise ranges. The strict comparisons appear in the written proofs of 14 December 2026. Their Lean proofs were added on 31 December~\cite{LeanVersion}. The exposition follows the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/r411-karlin-endpoint/PROOF.md}{archived proof}~\cite{Archive}.

The accompanying package contains 321 Lean source files.

\kiwideclarations{Archive}{the endpoint theorem and the strict comparisons}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}